\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Entropy production from unordered occupation records: information limits and calibrated estimation},pdfauthor={Mark Gladden},pdfsubject={C107 / CXS61-01a; retained scientific scope}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\diver}{div}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\clip}{clip}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\OO}{\mathcal O}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\MM}{\mathcal M}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\trans}{\mathsf T}
\newcommand{\av}{\frac{1}{2\pi}\int_{S^1}}
\title{Entropy production from unordered occupation records:\\information limits and calibrated estimation}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{5 November 2026}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
Can dissipation be inferred when an observation retains where a diffusion spent time but not the order of its visits? We study independent stationary occupation records on the two-dimensional torus, each of one fixed, known duration. Exact first and second population moments over all smooth spatial observables determine the density, diffusion tensor, and outer product of the irreversible drift, hence the entropy-production rate. The mechanism is spatial: a high-frequency covariance deficit reveals the squared drift while remaining invariant under stationary time reversal. For a fixed $C^s$ current-velocity class, every estimator based on the complete records satisfies an absolute-risk lower bound of order $[N\log(eN)]^{-s/(2s+1)}$. A multiscale quadratic construction attains an upper bound of order $[\log^3(eN)/N]^{s/(2s+1)}$, including an unknown constant diffusion tensor and an unknown positive $C^{s+2}$ density. Thus the polynomial exponent, but not the logarithmic factors, matches. The construction requires increasing spatial resolution. A separate conditional transfer covers area-preserving deformations of scalar diffusion, with an explicit calibration-error budget. A restricted numerical pilot illustrates why improved moment fit need not improve entropy estimation; it does not validate the nonparametric rate.
\end{abstract}
\vspace{1em}}]

\section{Introduction}\label{sec:intro}
Suppose that each observation is an exposure: it reports the spatial occupation measure of a stationary diffusion during a known duration $T$, but not the sequence of positions, the endpoints, or any subdivision into shorter time windows. Different exposures remain separate. Can their fluctuations determine the entropy-production rate, and how accurately can that rate be estimated from finitely many exposures?

The mean occupation reveals only the stationary density. Fluctuations across exposures carry more information: processes with the same density can have different occupation covariances. Reversing a stationary path leaves its occupation record unchanged, but this does not make every irreversible process indistinguishable from a reversible one. Entropy production is itself unchanged by reversing the stationary current. Our target is its magnitude, not the orientation of a time arrow.

The thermodynamic content of time-symmetric fluctuations is established. Maes, Neto\v{c}n\'y, and Wynants study the coupled occupation and current fluctuations of driven diffusions in a long-time large-deviation framework~\cite{maes2008}. Duncan, Leli\`evre, and Pavliotis express additive-observable asymptotic variance through a nonreversible resolvent~\cite{duncan2016}; Dechant, Garnier-Brun, and Sasa bound correlation times thermodynamically~\cite{dechant2023}. Dieball and Godec analyze empirical-density and current fluctuations at finite spatial resolution, and explain why coarse graining matters in continuous space~\cite{dieball2022prr,dieball2022prl}. Their density-covariance calculations overlap directly with the observable used here. The present question is different: exact identification and statistical accuracy from many independent records at a \emph{single fixed duration}, with spatial resolution allowed to increase.

The distinction also separates this experiment from kinetic trajectory inference. Di Terlizzi gives a force-free kinetic expression for entropy production~\cite{diterlizzi2025}, and Baiesi and Di Terlizzi develop its estimation in CYNAR~\cite{cynar2026}. Their use of short-time correlation curvature requires temporal information that an occupation record does not supply. Likewise, short-experiment current inference~\cite{manikandan2020} uses ordered trajectories and a short-time limit. Here the duration stays fixed while spatial observables oscillate more rapidly. The kinetic/density decomposition used below is not a new thermodynamic identity; the contribution is its recovery and statistical analysis under this observation restriction.

The principal result is a pair of nonparametric absolute-risk bounds. The lower bound concerns \emph{all} measurable procedures based on complete occupation records, not just one moment design. The upper construction extracts an entropy-bearing constant term from high-pass quadratic statistics and cancels scale-dependent bias. Its two-sided weak-residual argument uses the same uniform $C^s$ current-velocity bound as the lower construction, with no hidden higher-derivative bound. Unknown constant diffusion and density are then handled without changing the polynomial exponent. Here \emph{calibration} means estimating these nuisance quantities, not calibrating confidence intervals.

Spatially variable diffusion is a separate extension, not part of that minimax theorem. On an area-preserving deformation of scalar diffusion, harmonic coordinates transfer the construction with an explicit error budget. The geometric framework is classical~\cite{desbrun2009,astala2004}. The accompanying constant-current numerical fit examines this transfer's practical limitations; it is not an implementation of the general nonparametric estimator.

Section~\ref{sec:model} states the experiment and rates. Section~\ref{sec:identification} explains the mechanism, first in an explicit model and then for variable coefficients. Sections~\ref{sec:lower}--\ref{sec:nuisance} give the lower bound and constructive upper bound. Sections~\ref{sec:geometry}--\ref{sec:pilot} treat the conditional extension and its numerical diagnostic. The appendices supply the analytic arguments; Section~\ref{sec:verification} distinguishes these from numerical checks and the narrower formal evidence.

\section{Experiment and main statistical result}\label{sec:model}
Work on the unit torus $\T^2=\R^2/\Z^2$, with normalized Lebesgue measure. For smooth coefficients, write the generator as
\begin{equation}\label{eq:generator}
 Lf=\rho^{-1}\diver(\rho A\nabla f)+c\cdot\nabla f,
 \qquad \diver(\rho c)=0.
\end{equation}
Here $A(x)$ is symmetric positive definite, $\rho>0$ has integral one, and $c$ is the current velocity (the irreversible drift): the stationary probability current is $\rho c$. The It\^o covariance is $2A$; the full It\^o drift is $\diver A+A\nabla\log\rho+c$. All coordinates are observed and are even under time reversal. With Boltzmann's constant set to one, the stationary path-space entropy rate is
\begin{equation}\label{eq:entropy}
 \sigma(A,\rho,c)=\int_{\T^2}\rho\,c^\trans A^{-1}c\dd x.
\end{equation}
This is the usual irreversible-drift formula; see Da Costa and Pavliotis, Theorem~4.1~\cite{dacosta2023}. Hidden coordinates, unresolved reservoirs, and odd-parity variables would require a different physical interpretation and are not included.

The data are $N$ independent stationary paths observed only through
\begin{equation}\label{eq:observation}
 \OO_i=\int_0^T\delta_{X_t^{(i)}}\dd t,
 \qquad \OO_i(f)=\int_0^T f(X_t^{(i)})\dd t.
\end{equation}
The same fixed, known $T>0$ is used for every record. Complete ideal records permit every smooth $f$; finite implementations use explicitly chosen spatial integrals. There are no transition counts, endpoints, temporal lag labels, shorter subwindows, or observations at several durations. The sample size is the number of independent records, not the number of stored positions in a simulation. Pooling the records before forming quadratic features is a different and less informative operation. In particular, the observables $\OO_i(f)\OO_i(g)$ retain fluctuations that the pooled first moment alone does not. Unless another domain is displayed, spatial integrals below are over the unit torus; $\OO_i$ has mass $T$, whereas $\OO_i/T$ is a probability measure.

For the statistical theorem, $A$ is \emph{constant}. Fix an integer $s\ge1$, ellipticity bounds $0<d_-<d_+$, density bounds $0<\ell<1<u$, and fixed regularity radii. Let $\Theta_s$ consist of smooth triples satisfying
\begin{equation}\label{eq:class}
\begin{gathered}
 d_-I\preceq A\preceq d_+I,\qquad \ell\le\rho\le u,\quad \int\rho=1,\\
 \norm{\rho}_{C^{s+2}}\le P,\qquad \norm{c}_{C^s}\le R,
 \qquad \diver(\rho c)=0.
\end{gathered}
\end{equation}
Use the maximum of the componentwise derivative suprema in the $C^s$ norm. Each member is smooth, but derivatives above the displayed orders have no common bound. The estimator knows these class bounds, $s$, $T$, and the torus, not the actual $A$, $\rho$, or $c$. Assume that the class contains a nontrivial neighborhood of the uniform-density, fixed scalar-diffusion subproblem. Define
\begin{equation}\label{eq:risk}
 \mathcal R_N(\Theta_s)=\inf_{\widehat\sigma}
 \sup_{\theta\in\Theta_s}\E_\theta|\widehat\sigma-\sigma(\theta)|.
\end{equation}
The infimum ranges over all measurable functions of the $N$ complete records.

\begin{theorem}[Occupation-only entropy rates]\label{thm:main}
For the preceding fixed class and all sufficiently large $N$, there are constants $0<c_*\le C_*<\infty$ such that
\begin{equation}\label{eq:rates}
 \frac{c_*}{[N\log(eN)]^{s/(2s+1)}}
 \le\mathcal R_N(\Theta_s)
 \le C_*\left[\frac{\log^3(eN)}{N}\right]^{s/(2s+1)}.
\end{equation}
The lower bound already holds for known $A=DI$ and $\rho=1$. The upper bound is attained by a finite-spatial-integral construction with whole-record sample splitting. The same upper exponent holds in the known-$D$, uniform-density subproblem without a density pilot.
\end{theorem}

The bounds match only in their \emph{polynomial exponent}. The logarithmic gap is not closed, and no sharp minimax equivalent, efficient constant, adaptation to unknown $s$, or calibrated finite-sample confidence interval is asserted. For example, $s=1$ gives exponent $1/3$ and $s=2$ gives $2/5$; no finite $s$ gives a root-$N$ nonparametric rate. The constants depend on the displayed class, the fixed duration, and the selected probes; they need not be practical. The spatial resolution and number of integrals increase with $N$.

\begin{table*}[t]
\centering\small
\caption{Distinct information statements. In every row, records retain only unordered spatial occupation and have the same fixed duration $T$. ``Exact moments'' means population moments over all indicated observables, not two measured scalar quantities.}\label{tab:scope}
\begin{tabularx}{\textwidth}{@{}p{0.19\textwidth}p{0.27\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Statement & Assumptions and data & Conclusion and boundary\\\midrule
Exact identification & Smooth elliptic variable $A$, positive smooth $\rho$; exact first and second moments for all smooth $f,g$ & Recover $\rho,A,cc^\trans$, hence $\sigma$; no stable finite-band inversion is supplied.\\[3pt]
Nonparametric rates & Constant unknown $A$, $c$ uniformly $C^s$, $\rho$ uniformly positive $C^{s+2}$; $N$ complete records & Bounds~\eqref{eq:rates}; only the polynomial exponent matches. Finite implementations need increasing resolution.\\[3pt]
Geometric transfer & $A$ is the area-preserving push-forward of $DI$, $\rho=1$; independent calibration and evaluation records & Conditional error~\eqref{eq:transfer}; not a theorem for arbitrary variable $A$ or unknown nonuniform $\rho$.\\[3pt]
Acquisition obstruction & Variable anisotropic tensor in fixed physical coordinates; unknown bounded calibration or a fixed known raster & Lower bounds for \emph{tensor} loss, including zero-entropy pairs; not entropy lower bounds.\\\bottomrule
\end{tabularx}
\end{table*}

\paragraph{Proof architecture.}
Section~\ref{sec:lower} and Appendix~\ref{app:lower} compare complete-record likelihoods. Proposition~\ref{prop:biasnoise}, proved in Appendices~\ref{app:upper}--\ref{app:noise}, controls the scalar statistic's bias and noise. Appendix~\ref{app:nuisance} adds constant-tensor and density calibration. The geometric and acquisition results in Appendices~\ref{app:geometry}--\ref{app:acqlower} are not needed to prove Theorem~\ref{thm:main}. Figure~\ref{fig:workflow} shows the actual sample split used for its upper bound.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{figures/occupation_workflow.pdf}
\caption{The upper-bound construction for unknown constant $A$ and density $\rho$. Whole records are split, never subdivided in time. The density pilot is independent of the evaluation group; the tensor and score estimates within the evaluation group may be dependent. Products are formed within a record before averaging. Every input is a spatial occupation integral, with increasing resolution as $N$ grows. This diagram describes the theoretical estimator, not the separate geometric pilot.}\label{fig:workflow}
\end{figure*}

\section{What exact occupation fluctuations determine}\label{sec:identification}
\subsection{A constant-current example}
Take $A=DI$, $\rho=1$, and $c(x)=v$ constant. Every value of $v$ gives the same mean occupation, but the Fourier fluctuation at $k\ne0$ is
\begin{equation}\label{eq:pilotmoment}
\begin{gathered}
 \kappa_k(D,v):=\frac{\E|\OO(e_k)|^2}{2T}
 =\Re\left[\frac1{\alpha_k}
 +\frac{\operatorname{expm1}(-T\alpha_k)}{T\alpha_k^2}\right],\\
 e_k(x)=e^{2\pi i k\cdot x},\qquad
 \alpha_k=4\pi^2D|k|^2-2\pi i k\cdot v.
\end{gathered}
\end{equation}
Indeed the mode correlation is $\exp(-t\alpha_k)$, and integrating it against $1-t/T$ gives this formula. Complex conjugation shows that $v$ and $-v$ have identical moments. For a fixed nonzero lattice direction $k_0$, let $k=nk_0$, $u=k_0/|k_0|$, and $\lambda_k=4\pi^2D|k|^2$. Then
\begin{equation}\label{eq:constantmechanism}
 \lambda_k^2[\kappa_k(D,0)-\kappa_k(D,v)]
 \longrightarrow \frac{(v\cdot u)^2}{D}.
\end{equation}
The unscaled deficit is small, of order $|k|^{-4}$, but its coefficient contains the directional squared current velocity. Angular averaging gives $|v|^2/(2D)=\sigma/2$. Figure~\ref{fig:mechanism} illustrates this existing high-frequency coefficient, not a statistical experiment. The same coefficient appears locally in the general argument below.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figures/constant_current_mechanism.pdf}
\caption{Exact fixed-duration moments in~\eqref{eq:pilotmoment}, with $D=0.08$, $T=1$, $v=(0.7,-0.35)$ and $k=nk_0$. Solid curves show the scaled covariance deficit; dotted lines mark $(v\cdot u)^2/D$. All curves are unchanged by $v\mapsto-v$. This is an analytic illustration, with no fitted data, noise or uncertainty estimate.}\label{fig:mechanism}
\end{figure}

\subsection{Identification for variable coefficients}
For this section only, allow smooth variable $A$ in~\eqref{eq:generator}. In $L^2(\rho)$, put
\begin{equation}\label{eq:operators}
 \HH=-\rho^{-1}\diver(\rho A\nabla),\qquad
 \CC=c\cdot\nabla,\qquad B=\HH-\CC.
\end{equation}
On the mean-zero subspace, $\HH$ is positive self-adjoint and $\CC^*=-\CC$. Let $R=B^{-1}$ and $P_0=\HH^{-1}$. We use inner products conjugate-linear in the first slot. The half-covariance operator is
\begin{equation}\label{eq:finiteT}
 \begin{split}
 K_T&=\Sym\{R-T^{-1}R^2(I-e^{-TB})\},\\
 T^{-1}\Cov(\OO(f),\OO(g))&=2\ip{f}{K_Tg}_\rho
 \end{split}
\end{equation}
for real centered $f,g$, with the usual complex extension. This follows by integrating the stationary two-time covariance over the square $[0,T]^2$.

The asymptotic counterpart is the resolvent identity of Duncan, Leli\`evre, and Pavliotis~\cite[Lemma~3, Eq.~(28)]{duncan2016},
\begin{equation}\label{eq:dlp}
 \Sym R=(\HH+\CC^*\HH^{-1}\CC)^{-1}.
\end{equation}
Our fixed-duration analysis retains the $T^{-1}R^2$ and heat terms in~\eqref{eq:finiteT}; replacing $K_T$ by its infinite-time limit would change the experiment.

\begin{theorem}[Identification at one duration]\label{thm:ident}
For smooth coefficients satisfying~\eqref{eq:generator} with uniform ellipticity and strictly positive density, the first and second population occupation moments at any fixed $T>0$, for all smooth spatial observables, determine $\rho$, $A$, $cc^\trans$, and $\sigma$.
\end{theorem}

The first moments give $\rho$. Write $p(x,\xi)=\xi^\trans A(x)\xi$. The principal symbol of $K_T$ is $p^{-1}$, determining $A$. Once $\rho,A$ are known, the reversible comparator
\begin{equation}\label{eq:reversible}
 K_{\HH,T}=P_0-T^{-1}P_0^2(I-e^{-T\HH})
\end{equation}
is known. Its difference from $K_T$ has order $-4$ and principal symbol
\begin{equation}\label{eq:symbol}
 \frac{(c(x)\cdot\xi)^2}{[\xi^\trans A(x)\xi]^3}.
\end{equation}
Varying $\xi$ recovers the quadratic form $cc^\trans$. Appendix~\ref{app:ident} derives these symbols, including the cancellation in the finite-$T$ correction.

Thus unordered occupations need not determine the orientation of the stationary current to determine entropy. Indeed, stationary reversal sends $c$ to $-c$ and leaves the complete occupation law unchanged. The theorem does not claim generator reconstruction modulo a single sign for every smooth current. Nor does it say that a fixed finite set of observables determines $\sigma$. Localization and arbitrarily high spatial frequencies are part of its exact-data premise.

There is also no claim that $K_{\HH,T}-K_T$ is globally positive at finite $T$. The long-time variance ordering associated with~\eqref{eq:dlp} cannot be transferred to every finite-duration covariance. The high-frequency coefficient~\eqref{eq:symbol}, rather than a global finite-$T$ ordering, is what the estimator uses. Recovering an order-$|k|^{-4}$ deficit explains why exact identification need not imply stable estimation: the rescaling that exposes the signal also amplifies fluctuations and acquisition errors.

\section{An information bound for complete records}\label{sec:lower}
We prove the lower half of Theorem~\ref{thm:main} in the contained model $L=D\Delta+c\cdot\nabla$, $\rho=1$. Let $Q_c$ denote the law of one occupation record. The construction uses weak local circulations whose collective squared magnitude is hard to detect after time ordering is discarded; it does not assume that each local sign is separately invisible.

Choose a smooth stream function supported strictly inside the unit square, and let $b=(\partial_2\psi,-\partial_1\psi)$, normalized by $\int|b|^2=1$. Tile the torus by $m^2$ cells of side $h=m^{-1}$ and set
\begin{equation}\label{eq:hardfamily}
 c_{\varepsilon,a}(x)=a\sum_{j=1}^{m^2}\varepsilon_j
 b((x-x_j)/h),\quad
 a=\gamma h^s,\quad\varepsilon_j\in\{-1,1\}.
\end{equation}
A fixed sufficiently small $\gamma>0$ puts every member in one $C^s$ ball. Their entropy is $a^2/D$, independently of the signs.

The comparison is made through a richer auxiliary experiment. Let $P_c$ be the stationary path law and $\overline P_c=(P_c+P_{-c})/2$. Both components have the same occupation push-forward $Q_c$. If $\ell_c$ is the Girsanov likelihood against stationary Brownian motion, define $\overline\ell_c=(\ell_c+\ell_{-c})/2$. A Feynman--Kac bound gives
\begin{equation}\label{eq:likelihoodkernel}
 \E_0(\overline\ell_c\overline\ell_d)
 \le \exp\left\{\frac{2T}{D}\norm{v-\bar v}_{-1}^2
                   +\frac{T^2\bar v^2}{2}\right\},
 \quad v=\frac{c\cdot d}{2D},
\end{equation}
provided the centered potential is sufficiently small. The $H^{-1}$ norm is for the mean-zero Laplacian. The skew drift drops out of the real quadratic form; this is the standard Feynman--Kac semigroup strategy discussed by Birrell and Rey-Bellet~\cite[Sec.~3.1]{birrell2025}. No assertion that an It\^o integral is conditionally Gaussian given its path-dependent integrand is used.

For two independent sign draws, the overlap in~\eqref{eq:likelihoodkernel} is a Rademacher quadratic form with a positive Gram matrix $G_m$. In two dimensions,
\begin{equation}\label{eq:gramorder}
 \tr G_m\le C m^{-2}\log(em).
\end{equation}
Gaussian comparison for this quadratic form bounds the chi-squared divergence of the alternative mixture. The elementary comparison is in the same family as the exponential-moment method of Hsu, Kakade, and Zhang~\cite[Remark~2.3]{hsu2012}; Appendix~\ref{app:lower} gives the exact form used here.

The alternative prior chooses the entire sign pattern \emph{once}, and keeps the resulting physical current fixed across all $N$ records:
\begin{equation}\label{eq:mixture}
 Q_{\mathrm{mix},N}=\E_\varepsilon[Q_{c_{\varepsilon,a}}^{\otimes N}].
\end{equation}
It is not $(\E_\varepsilon Q_{c_{\varepsilon,a}})^{\otimes N}$. When $Na^4m^{-2}\log(em)$ is a sufficiently small constant, data processing and the likelihood bound keep this mixture close to $Q_0^{\otimes N}$. Testing zero entropy against the common alternative entropy $a^2/D$ yields risk at least a fixed multiple of $a^2$. Taking
\begin{equation}\label{eq:lowerresolution}
 m\asymp[N\log(eN)]^{1/(4s+2)}
\end{equation}
proves the lower rate. Because the comparison uses the full occupation laws, changing spatial features or using nonlinear processing cannot evade this lower bound within the stated experiment.

\section{A calibrated multiscale construction}\label{sec:upper}
First assume $A=DI$ and $\rho=1$ are known. Put $e_k(x)=e^{2\pi i k\cdot x}$ and $\lambda_k=4\pi^2D|k|^2$. Fix a real radial $\psi\in C_c^\infty(\R^2)$ supported in a ball of radius less than $1/2$, and define
\begin{equation}\label{eq:probe}
 g=\frac{(-\Delta)^s\psi}{\norm{(-\Delta)^s\psi}_2},\qquad
 p_{m,k}=m^{-2}|\widehat g(k/m)|^2.
\end{equation}
The Euclidean Fourier transform uses phase $e^{-2\pi i\xi\cdot x}$. With $h=m^{-1}$, periodize $g((x-y)/h)$ and denote it by $g_{h,y}$. The record statistic and its exact reversible baseline are
\begin{equation}\label{eq:statistic}
\begin{aligned}
 W_m(\OO)&=\frac1{2Th^2}\int\OO(-D\Delta g_{h,y})^2\dd y\\
 &=\frac1{2T}\sum_{k\ne0}\lambda_k^2p_{m,k}|\OO(e_k)|^2,\\
 \beta_m&=\sum_{k\ne0}p_{m,k}\left[\lambda_k-
                   \frac{1-e^{-T\lambda_k}}{T}\right].
\end{aligned}
\end{equation}
All quadratic products are formed before averaging records. The high derivatives in the known probe $g$ impose no additional regularity assumption on the unknown current velocity.

\begin{proposition}[Uniform bias and noise]\label{prop:biasnoise}
On the fixed solenoidal $C^s$ current class, for integer $m\ge1$,
\begin{equation}\label{eq:expansion}
 \beta_m-\E_cW_m
  =\frac{\sigma}{2}+\sum_{j=1}^{s-1}b_j(c)m^{-2j}
     +O(m^{-2s}),
\end{equation}
with uniformly bounded coefficients and remainder. Also
\begin{equation}\label{eq:noise}
 \Var_c(W_m)\le C m^2\log^3(em).
\end{equation}
Only $C^s$ bounds on $c$ enter these constants; $T$ is fixed, not asymptotically large.
\end{proposition}

The main regularity point deserves emphasis. A one-sided strong parametrix would ask for extra derivatives. Instead, construct short approximate inverses for $B+z$ and its adjoint, each with $H^{-1}$ residual $O(|k|^{-s-2})$. Solenoidality controls near-resonance between a current frequency and the probing frequency. The exact primal--dual residual identity then gives a diagonal error $O(|k|^{-2s-4})$. Pairing opposite frequencies removes odd powers. A killing-parameter derivative treats the squared resolvent, and a two-sided positive-time heat estimate treats the remaining finite-$T$ term. These details are in Appendix~\ref{app:upper}. Residual duality is classical; the issue here is its finite-regularity use in this observation problem, not the invention of a general error-estimation principle~\cite{becker2001}.

The high-pass choice~\eqref{eq:probe} makes the scalar angular coefficients compatible with exact Poisson-summation identities. The leading angular average is $\int|c|^2/(2D)$. For the variance, a localized Brownian martingale argument gives an $L^4$ bound of order $m\log^{3/2}(em)$; a same-diffusion Girsanov comparison transfers it to bounded currents. Orthogonal martingale increments on disjoint spatial supports are not treated as independent. Appendix~\ref{app:noise} supplies this argument.

Choose the unique weights $a_0,\ldots,a_{s-1}$ such that
\begin{equation}\label{eq:weights}
 \sum_{j=0}^{s-1}a_j=1,\qquad
 \sum_{j=0}^{s-1}a_j4^{-j\ell}=0\quad(1\le\ell<s).
\end{equation}
Richardson extrapolation is a standard bias-cancellation device; see Bach for a systematic discussion including its potentially large constants~\cite{bach2020}. Set
\begin{equation}\label{eq:scalar_estimator}
 \widetilde\sigma_m=2\sum_{j=0}^{s-1}a_j
 \left[\beta_{2^jm}-\frac1N\sum_{i=1}^NW_{2^jm}(\OO_i)\right],
\end{equation}
and clip to a known interval containing the entropy range, for example $[0,2R^2/D]$ with our norm convention. The scales use the same records and are generally correlated. The $L^2$ triangle inequality, not scale independence, gives
\begin{equation}\label{eq:finite_m_risk}
 \sup_c\E|\widehat\sigma_m-\sigma|
 \le C\left[m^{-2s}+\frac{m\log^{3/2}(em)}{\sqrt N}\right].
\end{equation}
Balancing at $m\asymp[N/\log^3(eN)]^{1/(4s+2)}$ proves the known-background upper rate.

\subsection{Resolution is part of the construction}
At each scale $M=2^jm$, truncate to $\norm{k}_\infty\le M^2$. Rapid Fourier decay gives deterministic error $O(M^{-2s-2})$, with $O_s(m^4)$ channels in total. This is a sufficient, not optimal, channel count. Uniform error at most $e$ in each unnormalized integral $\OO(e_k)$ adds
\begin{equation}\label{eq:finiteacq}
 C_s m^4\left(e+\frac{e^2}{2T}\right)
\end{equation}
to the entropy error. For normalized occupations displaced by at most $\delta$ in $W_1$, the corresponding bound is $C_T(m^5\delta+m^6\delta^2)$. A fixed acquisition error is therefore not harmless as $m$ grows.

Large scale ratios also matter. At $s=12$, the known-background construction uses 12 scales through $2048m$. The exact weight triangle multiplier $2\sum_j|a_j|2^j$ is approximately $6973.625$. This is an upper-bound multiplier, not a measured standard deviation. A diffusion error in the growing baseline is amplified at order $m^2$; it cannot be addressed by a qualitative statement that diffusion has been consistently estimated.

\section{Unknown constant diffusion and density}\label{sec:nuisance}
The scalar construction explains the entropy coefficient, but its weights depend on $D$. To avoid supplying the true diffusion to the estimator, use a data-independent tensor statistic. Set $\nu_k=4\pi^2|k|^2$ and $u_k=k/|k|$, and define
\begin{equation}\label{eq:tensorstat}
 Y_m(\OO)=\frac1{2T}\sum_{k\ne0}\nu_k^2p_{m,k}
 u_ku_k^\trans|\OO(e_k)|^2.
\end{equation}
Its three entries are three statistics, not three spatial measurements. Each uses the increasing frequency band just described.

For constant $A$ and possibly nonuniform $\rho$, let
\begin{equation}\label{eq:fisherdefs}
 J=\int\frac{\nabla\rho\nabla\rho^\trans}{\rho},\quad
 S=\int\rho cc^\trans,\quad E=S-AJA,
\end{equation}
and write $d(u)=u^\trans Au$ and $G=\int_{\R^2}|\nabla g|^2$. The uniform expansion is
\begin{equation}\label{eq:tensorexpansion}
 \E Y_m=Gm^2\MM(A)+B_0
       +\sum_{j=1}^{s-1}C_jm^{-2j}+O(m^{-2s}),
\end{equation}
where circle averages are normalized by $1/(2\pi)$ and
\begin{equation}\label{eq:angular}
\begin{aligned}
 \MM(A)&=\av\frac{uu^\trans}{d(u)}
        =\frac{A^{-1/2}}{\tr\sqrt A},\\
 B_0&=-\av uu^\trans\left[\frac1{Td(u)^2}
                         +\frac{u^\trans Eu}{d(u)^3}\right].
\end{aligned}
\end{equation}
The two-dimensional angular identity is equivalent to the eigenvalue relation for spatial-sign covariance proved by D\"urre, Vogel, and Fried~\cite[Proposition~1(3)]{duerre2014}. We use that established identity, not a new matrix-transform inversion. It yields
\begin{equation}\label{eq:inversekinetic}
\begin{aligned}
 A&=\frac{\MM(A)^{-2}}{\tr\MM(A)^{-1}},\\
 K_{\rm kin}:=\sigma-\tr(AJ)
   &=-2\sqrt{\det A}\,\tr(AB_0)-\frac2T.
\end{aligned}
\end{equation}
This separates an occupation-derived kinetic term from the familiar density/Fisher contribution in kinetic entropy inference~\cite{diterlizzi2025,cynar2026}.

Both the growing coefficient and intercept in~\eqref{eq:tensorexpansion} are fitted linearly at $s+1$ scales before any matrix inversion. Spectrally clip the fitted $\MM(A)$ to $[(2d_+)^{-1},(2d_-)^{-1}]$, invert by~\eqref{eq:inversekinetic}, and clip the resulting tensor to $[d_-,d_+]$. These are Frobenius projections onto the corresponding matrix intervals. For $n$ records, the resulting estimates satisfy
\begin{equation}\label{eq:tensorrisk}
\begin{aligned}
 \E\norm{\widehat A-A}_F
 &\le C\left[m^{-2s-2}+\frac{\log^{3/2}(em)}{m\sqrt n}\right],\\
 \E|\widehat K_{\rm kin}-K_{\rm kin}|
 &\le C\left[m^{-2s}+\frac{m\log^{3/2}(em)}{\sqrt n}\right].
\end{aligned}
\end{equation}
No independence between the fitted slope and intercept is assumed.

\paragraph{Ideal records versus finite resolution.}
An ideal complete record contains infinitely many spatial scales. In fact Appendix~\ref{app:nuisance} proves that $4^{-j}Y_{2^j}(\OO)$ converges almost surely to $G\MM(A)$ from a \emph{single} exact record, identifying constant $A$. This does not give a finite-resolution instrument, and does not identify an arbitrary density from one record. Thus~\eqref{eq:tensorrisk} is a constructive calibration guarantee at the chosen resolution, not an information lower bound for estimating $A$. The entropy lower bound already holds with $A$ and $\rho$ known.

Three technical distinctions are important. First, $\rho$ is unknown, so~\eqref{eq:tensorstat} uses raw powers, not oracle-centered integrals. The extra term is exactly $(T/2)|\int\rho e_k|^2$ in the scalar covariance diagonal and is absorbed by the weighted remainder using $C^{s+2}$ density regularity. Second, anisotropic angular coefficients are rational, not polynomial; their lattice error is bounded rather than set to zero. Third, the reference likelihood contains the initial-density factor $\rho(X_0)$. Omitting it compares the wrong stationary experiments. Appendix~\ref{app:nuisance} details all three points.

\subsection{Estimating the density functional}
Split the \emph{records} into two groups of comparable sizes $n_0,n_1$. From the first group, estimate the low Fourier coefficients of $\rho$ using $\OO_i(e_k)/T$. With a smooth cutoff at frequency $K$, project the resulting real trigonometric polynomial in the $H^1$ metric onto the closed convex set
\begin{equation}\label{eq:densityconstraints}
 \int q=1,\quad \ell/2\le q\le2u,\quad
 \norm q_{C^2}\le Q,
\end{equation}
within the same finite Fourier space. The known $Q$ is chosen from the class bounds. This gives a unique measurable theoretical pilot, not a claim that an efficient general constrained solver has been implemented. It obeys
\begin{equation}\label{eq:densityrisk}
 \E\norm{q-\rho}_{H^1}^2
 \le C(K^4/n_0+K^{-2s-2}).
\end{equation}

The matrix score correction is
\begin{equation}\label{eq:score}
 \mathcal S(q)=-2\frac{\nabla^2q}{q}
          +\frac{\nabla q\nabla q^\trans}{q^2},\qquad
 \widehat J=\frac1{n_1}\sum_{i\in\mathrm{eval}}\frac{\OO_i(\mathcal S(q))}{T}.
\end{equation}
An integration by parts gives the exact remainder
\begin{equation}\label{eq:scoreidentity}
 J-\int\rho \mathcal S(q)=\int\rho\,v_qv_q^\trans,
 \quad v_q=\nabla\log\rho-\nabla\log q.
\end{equation}
This is a matrix version of the classical score-matching/Fisher-divergence calculation of Hyv\"arinen~\cite[Theorem~1]{hyvarinen2005}. Its use here is a functional correction under an occupation-only observation protocol.

Conditional on the pilot, the evaluation variance is bounded, and the bias is quadratic in the pilot's $H^1$ error. Choosing $K\asymp n_0^{1/(2s+6)}$ gives
\begin{equation}\label{eq:Jrisk}
 \E\norm{\widehat J-J}_F\le C N^{-1/2},\qquad s\ge1.
\end{equation}
A finite geometric series for $1/q$ and $1/q^2$, of length $O(\log N)$, makes the score itself a finite Fourier instrument, with negligible approximation error. This is not a Fisher-efficiency claim.

Use the second group for $\widehat A$, $\widehat B_0$, and $\widehat J$, and set
\begin{equation}\label{eq:finalestimator}
 \widehat\sigma=\clip_{[0,2R^2/d_-]}
 \left[-2\sqrt{\det\widehat A}\,\tr(\widehat A\widehat B_0)
 -\frac2T+\tr(\widehat A\widehat J)\right].
\end{equation}
The three fitted quantities may be dependent. Splitting products against the bounded true matrices gives the deterministic error bound by $C(\norm{\widehat A-A}+\norm{\widehat B_0-B_0}+\norm{\widehat J-J})$. Equations~\eqref{eq:tensorrisk} and~\eqref{eq:Jrisk} prove the upper half of Theorem~\ref{thm:main}; the lower half is unchanged by enlarging the parameter class.

\paragraph{Construction in order.}
Choose $m\asymp[N/\log^3(eN)]^{1/(4s+2)}$ and $K\asymp n_0^{1/(2s+6)}$ from the known class. Fit $q$ using the pilot records only. On the evaluation records, average the raw $Y_{2^jm}$ at $j=0,\ldots,s$, fit their growing term and intercept with the explicit weights in Appendix~\ref{app:nuisance}, and apply the two spectral clips around the angular inversion. Evaluate the finite Fourier approximation to $\mathcal S(q)$ on those same evaluation records. Finally use~\eqref{eq:finalestimator}. Frequency cutoffs, reciprocal-series truncation and acquisition tolerances are specified in Sections~\ref{sec:upper} and Appendix~\ref{app:nuisance}; no true density, true diffusion or temporal lag is an input. This is a fully specified existence construction, not a claim that the constrained projection and high-order scale range are computationally efficient.

\section{A restricted variable-diffusion transfer}\label{sec:geometry}
We now change the parameter class, not the meaning of the data. Suppose $Y$ has generator $D\Delta+c_0\cdot\nabla$, with $\diver c_0=0$, and let
\begin{equation}\label{eq:pushforward}
 X=F(Y),\quad \det DF=1,\quad
 A(Fy)=D\,DF(y)DF(y)^\trans.
\end{equation}
The smooth diffeomorphism $F$ is isotopic to the identity. The class has fixed bounds on $D$, $c_0$ in $C^s$, and $F,F^{-1}$ through order $\max(3,s+1)$, as well as fixed ellipticity. Then $\rho=1$, $c(Fy)=DF(y)c_0(y)$, and
\begin{equation}\label{eq:invariance}
 \sigma=\int c^\trans A^{-1}c
       =D^{-1}\int|c_0|^2.
\end{equation}
This area-preserving scalar-flat class is substantially smaller than all variable elliptic tensors.

The inverse lift $H(x)=x+v(x)$, with mean-zero periodic $v$, solves
\begin{equation}\label{eq:harmonic}
 \int\nabla\varphi\cdot A\nabla H_i=0,
 \qquad DH\,A\,DH^\trans=DI,\quad \det DH=1.
\end{equation}
Harmonic coordinates and transformed conductivities are classical~\cite{desbrun2009}. In general they do not make a tensor constant; the last two identities use the restricted class~\eqref{eq:pushforward}. The equation is for $\diver(A\nabla)$, not for the full generator $L$.

Let $N_0$ independent calibration records supply a spectrally clipped field $\widehat A$, with
\begin{equation}\label{eq:epsA}
 \varepsilon_A=\E\int\norm{\widehat A-A}_F.
\end{equation}
Solve the weak harmonic equations with $\widehat A$ to obtain $\widehat H$. The solution need not be a diffeomorphism. Define its effective energy matrix and scalar estimate by
\begin{equation}\label{eq:effectiveenergy}
 \widehat E_{ij}=\int\nabla\widehat H_i\cdot\widehat A\nabla\widehat H_j,
 \qquad\widehat D=\clip_{[d_0,d_1]}(\tr\widehat E/2).
\end{equation}
An energy estimate and a signed variational identity give
\begin{equation}\label{eq:geostability}
 \E\norm{\widehat H-H}_{L^1}\le C\sqrt{\varepsilon_A},
 \qquad \E|\widehat D-D|\le C\varepsilon_A.
\end{equation}
The sharper scalar estimate follows from the identity, not from a crude norm comparison; Appendix~\ref{app:geometry} gives its sign explicitly.

\begin{theorem}[Conditional geometric transfer]\label{thm:transfer}
Use $n$ independent evaluation records, disjoint from the calibration group, to evaluate the scalar estimator~\eqref{eq:scalar_estimator} on $\OO_i(e_k\circ\widehat H)$ with $\widehat D$. Under the stated class bounds and the base estimates of Proposition~\ref{prop:biasnoise},
\begin{equation}\label{eq:transfer}
\begin{split}
 \E|\widehat\sigma-\sigma|\le C\bigg[&m^{-2s}
 +\frac{m\log^{3/2}(em)}{\sqrt n}
 +m^5\sqrt{\varepsilon_A}+m^2\varepsilon_A\\
 &+m^5\eta_H+m^2\eta_D+E_{\rm acq}(m)\bigg].
\end{split}
\end{equation}
Here $\eta_H,\eta_D$ bound the additional expected map and scalar numerical errors in the norms of~\eqref{eq:geostability}; $E_{\rm acq}$ is the error in acquiring the transformed spatial integrals. With these three allowances zero and $\varepsilon_A\le1$, an appropriate finite scale gives
\begin{equation}\label{eq:transferoptimized}
 C\left[\left(\frac{\log^3(en)}n\right)^{s/(2s+1)}
            +\varepsilon_A^{s/(2s+5)}\right].
\end{equation}
\end{theorem}

The theorem compares phase integrals directly; it does not assume that the learned-coordinate process has an exactly flattened generator. Whole-record sample splitting permits conditioning on the learned map. A smooth numerical map with known Lipschitz constant $L_H$ and normalized $W_1$ acquisition error $\delta$ gives
\begin{equation}\label{eq:transformedacq}
 E_{\rm acq}(m)\le C(m^5L_H\delta+m^6L_H^2\delta^2).
\end{equation}
The functions $e_k\circ\widehat H$ need not be finite Fourier polynomials in the original coordinates. The base theorem's original-coordinate channel count does not automatically apply after transformation.

\subsection{What tensor calibration does and does not supply}
A finite same-record tensor decoder is available under fixed $C^2$ tensor, $C^1$ drift, ellipticity, and upper/lower stationary-density bounds. It uses a fixed normalized Gaussian high-pass probe, unlike the compact high-order probe~\eqref{eq:probe}. Its local quadratic measure is normalized by the \emph{measured local occupation mass}. The literal matrix inverse is~\eqref{eq:inversekinetic}, with both spectral clips. Appendix~\ref{app:calibration} states the observable and the analytic premises.

Under those stochastic premises, for integrated Frobenius loss and unknown acquisition error at most $\delta$ in $W_1$ per record, the retained bound is
\begin{equation}\label{eq:localbound}
 \E\int\norm{\widehat A-A}_F
 \le C[\delta^{1/5}+e^{-c\sqrt{N_0}}+\tau],
\end{equation}
where $\tau$ is a separate implementation tolerance. This is not a sharp tensor minimax rate or a supremum-norm finite-acquisition theorem. Its derivation and stochastic premises are given in Appendix~\ref{app:calibration}; attribution and review history remain in the supporting record.

An unknown fixed spatial calibration already gives a lower bound $c\delta^{2/3}$ on a fixed $C^2$ tensor class, for every number of records. A known raster of side $a$ gives a separate lower bound $ca^r$ on a fixed $C^r$ tensor class. Both constructions use reversible, uniform-density examples with \emph{zero} entropy. They delimit tensor reconstruction, not entropy inference. The complete formulas in Appendix~\ref{app:acqlower} prevent treating a coordinate-dependent lower bound as a thermodynamic obstruction.

Neither constant determinant nor a small harmonic-equation residual certifies membership of~\eqref{eq:pushforward}. Appendix~\ref{app:geometry} gives an explicit counterexample. No calibrated statistical test of this geometric class is supplied.

\section{A restricted numerical pilot}\label{sec:pilot}
The saved pilot asks whether learned coordinates improve a low-dimensional moment fit, and whether that improvement carries over to entropy. It does \emph{not} run the high-order estimator of Theorem~\ref{thm:main}. The latent generator is $D\Delta+c_0\cdot\nabla$ with constant $c_0$, so the fitted moments are exactly~\eqref{eq:pilotmoment}. The fit uses six frequencies, $(1,0),(0,1),(1,1),(1,-1),(2,0),(0,2)$, fixes $D$ to the independently learned energy estimate, and uses truth-independent multistart least squares. Global reversal remains unresolved; neither global optimization nor uncertainty coverage is certified.

Here $D=0.08$, $T=1$, and the area-preserving warp is
\begin{equation}\label{eq:pilotwarp}
 x_1=y_1+0.08\sin(2\pi y_2),\qquad
 x_2=y_2+0.06\sin(2\pi x_1)
\end{equation}
modulo one. The driven and equilibrium experiments use $c_0=(0.7,-0.35)$ and $c_0=0$. Each has 256 calibration records and 2048 independent evaluation records. Calibration and evaluation histograms use $256^2$ and $128^2$ grids, respectively, with 32768 and 8192 latent time samples per record. An odd $65^2$ grid avoids an extraneous Nyquist null mode in the harmonic solver. Exact latent Brownian samples do not make occupation quadrature or PDE discretization exact.

\begin{table}[tb]
\centering\small
\caption{Two saved experiments, not repeated-sampling risk estimates. Raw and learned-map fits use the same learned $D$; the oracle uses the true map and true $D=0.08$. Moment residuals are relative six-moment residuals. No confidence intervals are available.}\label{tab:pilot}
\begin{tabular}{@{}lrr@{}}\toprule
 & Driven & Equilibrium\\\midrule
True entropy & 7.656250 & 0\\
Learned $D$ & 0.081885 & 0.081947\\[2pt]
Raw fitted entropy & 7.685682 & 0.580175\\
Learned-map entropy & 7.364183 & 0.038869\\
Oracle fitted entropy & 7.676317 & 0.309490\\[2pt]
Raw absolute error & 0.029432 & 0.580175\\
Learned-map absolute error & 0.292067 & 0.038869\\[2pt]
Raw moment residual & 0.116679 & 0.104255\\
Learned-map residual & 0.023410 & 0.038806\\
\bottomrule\end{tabular}
\end{table}

The driven fit becomes substantially better in moment space but worse in entropy: the relative residual falls from $0.11668$ to $0.02341$, while the absolute entropy error rises from $0.02943$ to $0.29207$ (Table~\ref{tab:pilot}). Figure~\ref{fig:pilotentropy} displays errors on a common scale. In equilibrium, the learned-map fit remains positive; the true-map, true-$D$ fit to the same evaluation sample is about $0.30949$. These are individual errors, not measurements of repeated-sampling bias or calibrated evidence against equilibrium. In particular, the smaller learned-map value does not establish that calibration has reduced bias.

The saved population-moment controls help separate model mismatch from sample fluctuations. With the learned map and learned $D$, the driven population fit gives $7.34424$, versus $7.65625$ with the true map and $D$. In equilibrium the corresponding learned-map population fit is essentially zero, although the saved-sample fit is $0.03887$. These controls condition on the saved calibration; they do not average over new calibration samples. The upward error in the learned diffusion scalar can offset positive fitted entropy, so apparently favorable equilibrium behavior is not by itself evidence of an accurately calibrated pipeline.

Halving temporal resolution changes the driven estimate by approximately $3.28\times10^{-5}$; halving spatial resolution changes it by approximately $0.02889$. These are sensitivity checks, not certified discretization bounds. Evaluation batches share the same learned map, so their variation omits calibration uncertainty. The pilot supplies neither an empirical minimax exponent nor a comparison of statistical efficiency with time-resolved methods. Evaluating the full procedure would require repeated independent calibration/evaluation experiments and an acquisition-error budget.

\begin{figure*}[t]
\centering
\includegraphics[width=0.49\textwidth]{figures/pilot_error_driven.pdf}\hfill
\includegraphics[width=0.49\textwidth]{figures/pilot_error_equilibrium.pdf}
\caption{Signed entropy errors $\widehat\sigma-\sigma$ for the saved experiments in Table~\ref{tab:pilot}. Both charts have the same horizontal scale; the vertical reference is zero error. Raw and learned-map fits share the learned $D$ within each experiment. The true-map, true-$D$ fit is an unavailable-in-practice control. The plotted points are individual fits, not means over repeated experiments; there are no estimated uncertainty bars.}\label{fig:pilotentropy}
\end{figure*}

\section{Formal and computational evidence}\label{sec:verification}
The identification, risk bounds, stochastic calibration estimates and geometric transfer are analytic arguments, supplied in the appendices and retained derivations. They are not fully formalized in Lean. The accepted CURRENT72 material verifies selected deterministic components: real $2\times2$ symmetrization and eigenvalue clipping, Frobenius projection and nonexpansiveness, spectral bounds, and the conditional decoder's two clips, together with earlier freezing and Gaussian-input interfaces. It does not establish the SDE, heat-kernel or martingale estimates, production of the observation/locality/coverage premises, acquisition bounds, entropy theorems or harmonic-coordinate chain. A missing Lean formalization is not a missing analytic argument; the latter must be assessed on its own proof.

The supplied formula suite and saved-fixture suite were replayed during this revision, with 324/324 and 102/102 checks passing. These are finite algebraic and numerical checks, not continuum proofs, interval certificates or regenerated full simulations. No new Lean build was performed: the historical accepted receipts are preserved, but the exact toolchain/manifest bytes, mathlib checkout and original verification tools are not all supplied. Declaration-level scope, historical module/dependency counts and fresh replay receipts are separated in the accompanying verification notes. Author-side and blinded AI reviews, including this revision, are not external human peer review.

\section{Discussion}\label{sec:discussion}
The results separate three questions. Complete population occupation fluctuations contain the entropy rate even though global reversal is invisible. Finite-record estimation on a fixed regularity class has a nonparametric cost, bounded above and below with exponent $s/(2s+1)$. Finally, finite spatial acquisition can erase coordinate information that an ideal occupation record retains. None of these statements licenses substitution of a fixed image, a pooled histogram, or a time-resolved trajectory for the experiment actually analyzed.

The main quantitative gap is logarithmic. Improving the lower mixture comparison or the upper quadratic-noise analysis may change those factors; the present results do not select their optimal values. The high-order constants, resolution growth, and constrained density pilot also leave a substantial gap between an existence theorem and an efficient implementation. A practical procedure needs its own uncertainty analysis and numerical error budget.

For variable diffusion, the retained result is a transfer theorem on an area-preserving scalar-flat class. It does not combine arbitrary geometry with unknown nonuniform density. An entropy-specific method might avoid some coordinate-dependent tensor reconstruction; the zero-entropy acquisition pairs do not rule that out. The numerical comparison shows why a better fit to a small collection of moments is not by itself evidence of a better entropy estimate.

Other retained branches concern finite-state occupation cumulants and orientation recovery from nonlocal covariance. They address different observation operators and targets and are summarized in a separate deferred-findings note rather than folded into the present rate theorem.

\section*{Research method and contributions}
Mark Gladden conceived and directed AbPh at EQP AI, engineered its prototype orchestration and catalyst workflow, developed controls, and supervised research, criticism, repair, formalization, and publication preparation. AI models contributed substantively to hypothesis generation, derivations, proof drafts, code, literature comparisons, criticism, and writing. This statement does not attribute every derivation personally to Gladden. Catalyst scenarios supplied prompts for research, not scientific evidence; this candidate does not establish the effectiveness of the catalyst method.

The manuscript reconstructs the retained cumulative findings into a single scientific argument. This revision reorganizes their presentation, adds literature context and illustrates an already retained exact-moment formula; it introduces no strengthened theorem or new simulation claim. The internal review history, claim-to-source map, adverse controls, and formal-scope limitations are preserved in the supporting package. Cited researchers did not participate in or endorse this work by virtue of being cited.

\section*{Acknowledgments and availability}
The author acknowledges the researchers whose methods and results are credited at their points of use, and the contributors to Lean and mathlib. EQP AI supported the prototype research workflow. The review package contains editable sources, the unchanged cumulative lineage, selected native derivations and numerical fixtures, reproduction instructions, a source/version index, and verification receipts. A public versioned archive identifier remains to be assigned before submission. This revised manuscript does not claim external human peer review or complete formal verification.

\clearpage\onecolumn
\appendix
\numberwithin{equation}{section}
\section{Fixed-duration identification}\label{app:ident}
This appendix uses smooth coefficients without a uniform finite-order regularity claim. All inverses act on the $\rho$-mean-zero subspace; the finite-rank centering projection does not change the principal symbols. Ellipticity on the compact torus gives a spectral gap for the symmetric part. Stationarity and $\diver(\rho c)=0$ give, for real $f,g$,
\begin{equation}\label{eq:cov_integral}
 \frac1T\Cov(\OO(f),\OO(g))
 =\int_0^T(1-t/T)
 \left[\ip{f}{e^{-tB}g}_\rho+\ip{g}{e^{-tB}f}_\rho\right]\dd t.
\end{equation}
Integrating the semigroup in this formula yields~\eqref{eq:finiteT} exactly. In particular, the $T^{-1}$ terms do not require a large-$T$ approximation.

Put $P_0=\HH^{-1}$. Elliptic parametrix composition gives
\begin{equation}\label{eq:Rsymbolseries}
 R=P_0+P_0\CC P_0+P_0\CC P_0\CC P_0+\Psi^{-5},
\end{equation}
where $\Psi^r$ denotes an operator of pseudodifferential order at most $r$. This is a finite high-frequency expansion, not a small-drift Neumann-series assumption. Toroidal symbol calculus and periodization are standard; Ruzhansky and Turunen give a global Fourier-series formulation~\cite{ruzhansky2008}. Since $P_0^*=P_0$ and $\CC^*=-\CC$, the term $P_0\CC P_0$ is skew-adjoint. Hence $\Sym R$ has order $-2$ principal symbol $p^{-1}$ and
\begin{equation}\label{eq:infinite_deficit_symbol}
 P_0-\Sym R=-P_0\CC P_0\CC P_0+\Psi^{-5},
 \qquad \operatorname{symb}_{-4}(P_0-\Sym R)=\frac{(c\cdot\xi)^2}{p^3}.
\end{equation}
For the squared resolvent,
\begin{equation}\label{eq:R2symbolseries}
 R^2=P_0^2+P_0^2\CC P_0+P_0\CC P_0^2+\Psi^{-6}.
\end{equation}
The two displayed terms linear in $\CC$ are skew-adjoint as a sum. Therefore $\Sym(R^2)-P_0^2\in\Psi^{-6}$. At each fixed $T>0$, the heat factors in~\eqref{eq:finiteT} and~\eqref{eq:reversible} are smoothing. Thus the finite-$T$ correction cannot alter the order $-4$ symbol in~\eqref{eq:infinite_deficit_symbol}.

For an explicit observation interpretation, take a smooth real cutoff $\chi$ in a coordinate chart and a real phase $\phi$ with $\nabla\phi\ne0$ on its support. Center $\chi\cos(n\phi)$ and $\chi\sin(n\phi)$ by their $\rho$ means. Let $V_T(n)$ be the sum of their two $T^{-1}$ occupation variances, and let $V_{\HH,T}(n)$ be the analogous sum for the reversible comparator. The symbol calculations imply
\begin{align}
 \lim_{n\to\infty}\frac{n^2}{2}V_T(n)
 &=\int\frac{\rho\chi^2}{\nabla\phi^\trans A\nabla\phi},\label{eq:packet1}\\
 \lim_{n\to\infty}\frac{n^4}{2}[V_{\HH,T}(n)-V_T(n)]
 &=\int\rho\chi^2\frac{(c\cdot\nabla\phi)^2}
                         {(\nabla\phi^\trans A\nabla\phi)^3}.
 \label{eq:packet2}
\end{align}
The means determine $\rho$. Varying the chart, cutoff, and nonzero phase gradient in~\eqref{eq:packet1} determines $A$, hence the reversible comparator. Equation~\eqref{eq:packet2} then determines every directional value of $cc^\trans$, and~\eqref{eq:entropy} follows. This proves Theorem~\ref{thm:ident}. The proof requires an entire collection of population spatial moments. It supplies neither a finite-band condition number nor a finite-sample uniform guarantee on the unrestricted smooth class.

\section{The complete-record lower bound}\label{app:lower}
We give the likelihood and mixture details of Section~\ref{sec:lower}. All constants in this appendix may depend on $s,R,D,T$ and the fixed cell profile, but not on $m,N$ or the signs.

\subsection{Reversal symmetrization and an exact cross-likelihood identity}
Under stationary Brownian motion $dX_t=\sqrt{2D}\dd W_t$, define
\begin{equation}\label{eq:girsanov_lower}
 Z_c=\frac1{\sqrt{2D}}\int_0^T c(X_t)\cdot\dd W_t,
 \qquad V_c=\frac1{2D}\int_0^T|c(X_t)|^2\dd t,
 \qquad\ell_c=e^{Z_c-V_c/2}.
\end{equation}
The bounded smooth solenoidal drifts preserve uniform initial density. Multiplication of the exponential likelihoods gives
\begin{equation}\label{eq:cross_exact}
 \E_0(\ell_c\ell_d)=\E_{c+d}\exp\{\OO(c\cdot d/(2D))\}.
\end{equation}
Time reversal preserves occupation and sends a stationary solenoidal drift $b$ to $-b$. Consequently the symmetrized likelihood kernel is exactly
\begin{equation}\label{eq:symcross}
 \mathcal K(c,d):=\E_0(\overline\ell_c\overline\ell_d)
 =\frac12\E_{c+d}e^{\OO(v)}+\frac12\E_{c-d}e^{-\OO(v)},
 \qquad v=c\cdot d/(2D).
\end{equation}
The global sign in each auxiliary path mixture is not a physical sign redraw in the alternative model. It is an information comparison: each mixture has the same occupation push-forward as its original drift.

\subsection{A drift-uniform Feynman--Kac estimate}
For a real function $f$ on the torus, write $\bar f=\int f$ and
\begin{equation}\label{eq:minusone}
 \norm{f-\bar f}_{-1}^2
 =\sum_{k\ne0}\frac{|\widehat f(k)|^2}{4\pi^2|k|^2}.
\end{equation}
Let $\lambda_1=4\pi^2$, $v_0=v-\bar v$, and assume $\norm{v_0}_\infty\le D\lambda_1/2$. For any solenoidal drift $b$ and real unit vector $f=\alpha+g$ in $L^2$, with $\int g=0$, the real quadratic form of $D\Delta+b\cdot\nabla+v$ is
\begin{equation}\label{eq:FKform}
 -D\norm{\nabla g}_2^2+\bar v
       +2\alpha\int v_0g+\int v_0g^2
 \le \bar v+\frac{2}{D}\norm{v_0}_{-1}^2.
\end{equation}
Indeed, the last integral uses at most half of the gradient energy by Poincar\'e, and the cross term is bounded by $2|\alpha|\norm{v_0}_{-1}\norm{\nabla g}_2$. The skew drift has zero real quadratic form. The same numerical-range bound holds after complexification. The Feynman--Kac semigroup estimate therefore gives
\begin{equation}\label{eq:FKbound}
 \E_b e^{\OO(v)}\le
 \exp\{T\bar v+(2T/D)\norm{v_0}_{-1}^2\}.
\end{equation}
Apply this to both terms of~\eqref{eq:symcross} and use $\cosh x\le e^{x^2/2}$ to obtain~\eqref{eq:likelihoodkernel}. This derivation is included to specify the potential condition and the absence of any drift-dependent constant.

\subsection{The spatial overlap matrix}
Let $q=|b|^2$, $Q_2=\int q^2$, $Q_\infty=\norm q_\infty$, and let $q_j(x)=q((x-x_j)/h)$, extended by zero outside its cell. Then $\int q_j=h^2$ and, for two sign patterns, $c_{\varepsilon,a}\cdot c_{\eta,a}=a^2w_r$ with
\begin{equation}
 w_r=\sum_jr_jq_j,\qquad r_j=\varepsilon_j\eta_j.
\end{equation}
Use the Hilbert norm $\norm f_*^2=(\int f)^2+\norm{f-\bar f}_{-1}^2$, and let $G_m$ be the Gram matrix of the $q_j$ in this norm. It is positive semidefinite. Fourier shells in the sup norm have $8n$ points. The bound $|\widehat q_j(k)|\le h^2$ up to frequency $m$, and Parseval above that frequency, imply
\begin{equation}\label{eq:gram_explicit}
 \tr G_m\le B_m:=m^{-2}
 \left[1+\frac{2}{\pi^2}\sum_{n=1}^m\frac1n
             +\frac{Q_2}{4\pi^2}\right].
\end{equation}
For example, the squared-mean contribution is $m^2h^4=m^{-2}$. The low-frequency contribution is at most $m^{-2}(2/\pi^2)\sum_{n\le m}n^{-1}$; the tail uses $(4\pi^2m^2)^{-1}\sum_j\norm{q_j}_2^2=Q_2/(4\pi^2m^2)$.

If $a^2(Q_\infty+1)\le D^2\lambda_1$, the potential condition is satisfied for every pair of signs. Equation~\eqref{eq:likelihoodkernel} yields
\begin{equation}\label{eq:kernelGram}
 \mathcal K(c_{\varepsilon,a},c_{\eta,a})
 \le e^{C_{D,T}a^4r^\trans G_mr},\qquad
 C_{D,T}=\max\{T/(2D^3),T^2/(8D^2)\}.
\end{equation}

\subsection{One prior across all records}
The likelihood of the auxiliary $N$-record mixture is $\E_\varepsilon\prod_{i=1}^N\overline\ell_{c_{\varepsilon,a}}(X^{(i)})$. Its second moment is bounded by
\begin{equation}\label{eq:mixturesecond}
 \E_r\exp\{t r^\trans G_mr\},\qquad t=NC_{D,T}a^4,
\end{equation}
where the $r_j$ are independent Rademacher signs only in this second-moment calculation. For $2t\norm G<1$, introduce a standard Gaussian vector $Z$ and use $\cosh x\le e^{x^2/2}$ coordinatewise:
\begin{equation}\label{eq:radgauss}
 \E_r e^{t r^\trans Gr}
 =\E_Z\E_r e^{\sqrt{2t}\,r^\trans G^{1/2}Z}
 \le\E_Z e^{tZ^\trans GZ}
 =\det(I-2tG)^{-1/2}.
\end{equation}
If $tB_m\le1/4$, then $-\tfrac12\log\det(I-2tG_m)\le2tB_m$. Data processing to occupations consequently gives
\begin{equation}\label{eq:chisquared}
 \chi^2(Q_{\mathrm{mix},N},Q_0^{\otimes N})
 \le e^{2NC_{D,T}a^4B_m}-1.
\end{equation}
Taking the exponent parameter $NC_{D,T}a^4B_m\le1/16$ makes the total variation less than $1/4$. The elementary reduction from estimation under absolute loss to testing the targets $0$ and $a^2/D$ then gives, conservatively,
\begin{equation}\label{eq:lowerriskexplicit}
 \inf_{\widehat\sigma}\sup_c\E_c|\widehat\sigma-\sigma(c)|
 \ge\frac{a^2}{8D}.
\end{equation}
Choose $a=\gamma m^{-s}$ with $\gamma$ small enough for the fixed $C^s$ class and potential bound. Then $Na^4B_m\le C N m^{-4s-2}\log(em)$, and~\eqref{eq:lowerresolution} ensures the required small constant. Equation~\eqref{eq:lowerriskexplicit} proves the lower half of~\eqref{eq:rates}. No finite-feature sufficiency, local asymptotic normality, or estimator unbiasedness is assumed.

\section{The fixed-regularity upper expansion}\label{app:upper}
Here $A=DI$, $\rho=1$, and $c$ is solenoidal with $\norm c_{C^s}\le R$. Let $P$ now denote projection onto the Lebesgue-mean-zero subspace, not the inverse $P_0$ of Appendix~\ref{app:ident}. Put $H=-D\Delta$, $B_c=H-c\cdot\nabla$, and $R_z=(B_c+z)^{-1}$ on this subspace. We use the homogeneous mean-zero $H^{-1}$ norm; full $H^1$ norms are used for unprojected amplitudes. On the fixed disk $|z|\le D\lambda_1/4$, coercivity gives
\begin{equation}\label{eq:weakcoercivity}
 \norm{R_z}_{H^{-1}_0\to H^1_0}\le\frac4{3D},\qquad \lambda_1=4\pi^2,
\end{equation}
when the $H^1_0$ norm is the gradient norm. Equivalent inhomogeneous norms change only constants.

\subsection{Modulation and the top derivative}
Write $K=2\pi k$, $\kappa=|K|$, and $\omega=K/\kappa$. A direct Fourier split gives
\begin{equation}\label{eq:genericmodulation}
 \norm{P(e_ka)}_{H^{-1}}
 \le C\kappa^{-1}\norm a_{H^1}.
\end{equation}
For a constant-coefficient differential operator $M_j$ of order $j$, with uniformly bounded coefficients depending on $\omega$, solenoidality improves the high-derivative bounds to
\begin{equation}\label{eq:divfreemodulation}
\begin{split}
 \norm{P[e_kM_s(c\cdot\omega)]}_{H^{-1}}&\le C\kappa^{-1}\norm c_{H^s},\\
 \norm{P[e_kM_{s+1}(c\cdot\omega)]}_{H^{-1}}&\le C\norm c_{H^s}.
\end{split}
\end{equation}
To see the gain at a possible resonance, let $L=2\pi l$ be a current frequency. Since $c_l\cdot L=0$,
\begin{equation}\label{eq:resonanceidentity}
 c_l\cdot\omega=\kappa^{-1}c_l\cdot(K+L).
\end{equation}
For $|L|\le2\kappa$, this cancels the $H^{-1}$ denominator near $K+L=0$; the exactly zero mode is projected away. For $|L|>2\kappa$, $|K+L|\ge |L|/2$, and the usual denominator supplies the derivative gain. This also proves the second estimate with one extra power of $|L|$. Non-solenoidal drifts need not satisfy these bounds.

Conjugating the differential operator gives
\begin{equation}\label{eq:conjugation}
 (B_c+z)(e_ku)=e_k[D\kappa^2u+\kappa P_\omega u+Q_zu],
 \quad P_\omega=-i(2D\omega\cdot\nabla+c\cdot\omega),\quad
 Q_z=H-c\cdot\nabla+z.
\end{equation}
Define a finite recurrence, stopped at $s$,
\begin{equation}\label{eq:recurrence}
 u_{-1}=0,\quad u_0=D^{-1},\qquad
 u_n=-D^{-1}(P_\omega u_{n-1}+Q_zu_{n-2}),\quad1\le n\le s,
\end{equation}
and the approximate inverse $v_k=P[e_k\sum_{n=0}^s\kappa^{-2-n}u_n]$. Every $u_n$ uses at most $n-1$ derivatives of $c$ and is uniformly bounded in $H^{s-n+1}$. Its highest-derivative part is linear:
\begin{equation}\label{eq:highestlinear}
 u_n=M_{n-1}(\omega,\partial)(c\cdot\omega)+u_n^{\rm low},
\end{equation}
where the remainder uses at most $n-2$ current derivatives. In the recurrence, differentiation advances the highest linear derivative, whereas multiplication by the current has lower derivative order. In Fourier variables its leading coefficient can be audited with
\begin{equation}\label{eq:cheby}
 \frac{i}{D^2}p_{n-1}(L,\omega)(c_l\cdot\omega),\quad
 p_0=1,\ p_1=-2\omega\cdot L,\quad
 p_j=-2(\omega\cdot L)p_{j-1}-|L|^2p_{j-2}.
\end{equation}
This identity is useful because it excludes a nonlinear factor multiplying the uncontrolled highest derivative.

Telescoping~\eqref{eq:recurrence} gives the weak residual
\begin{equation}\label{eq:weakresidual}
 r_k=e_k-(B_c+z)v_k
 =-P e_k[\kappa^{-s-1}a_s+\kappa^{-s-2}b_s],
 \quad a_s=P_\omega u_s+Q_zu_{s-1},\quad b_s=Q_zu_s.
\end{equation}
The linear-top-derivative structure implies
\begin{equation}\label{eq:residualsplit}
 a_s=M_s(c\cdot\omega)+a_{\rm low},\quad
 b_s=M_{s+1}(c\cdot\omega)+b_{\rm low},\quad
 \norm{a_{\rm low}}_{H^1}+\norm{b_{\rm low}}_2\le C.
\end{equation}
For $s=1$, the constant involving $z$ is part of $a_{\rm low}$. Applying~\eqref{eq:genericmodulation}--\eqref{eq:divfreemodulation} yields
\begin{equation}\label{eq:residualbound}
 \norm{r_k}_{H^{-1}_0}\le C\kappa^{-s-2}.
\end{equation}
The adjoint uses $-c$ and $\bar z$ and has an approximate inverse $w_k$ with the same residual bound. A strong $L^2$ estimate for $b_s$ is neither available uniformly under the stated assumptions nor needed.

\subsection{A two-sided diagonal identity}
Let $a_z(w,v)=\ip{w}{(B_c+z)v}$ denote the weak form. The exact identity
\begin{equation}\label{eq:dualidentity}
\begin{split}
 \ip{e}{R_ze}-\{\ip{e}{v}+\ip{w}{e}-a_z(w,v)\}
 =\ip{e-(B_c+z)^*w}{R_z[e-(B_c+z)v]}
\end{split}
\end{equation}
is valid by primal--dual algebra, with $H^{-1}/H^1$ duality on the right. Equations~\eqref{eq:weakcoercivity} and~\eqref{eq:residualbound} make the right side $O(\kappa^{-2s-4})$. The approximate inverses need not converge as the truncation order increases; $s$ is fixed.

Let $V_k,W_k$ denote the unprojected finite sums. Their means are $O(\kappa^{-s-3})$: the Fourier coefficient of $u_n$ at $-k$ costs $\kappa^{-(s-n+1)}$, and its prefactor is $\kappa^{-2-n}$. The difference between projected and unprojected corrected forms includes exactly $z\overline{\int W_k}\int V_k$, of size $O(\kappa^{-2s-6})$. It is bounded \emph{before} differentiating in $z$.

Expand the finite corrected form in~\eqref{eq:dualidentity}. Terms involving $Q_z$ are interpreted weakly, with one gradient on each amplitude. In particular, the top term is not bounded by a nonexistent uniform $\norm{Q_zu_s}_2$ estimate. Pairing $k$ and $-k$ cancels odd powers and gives
\begin{equation}\label{eq:pairedexpansion}
 \frac12\sum_{\epsilon=\pm1}\ip{e_{\epsilon k}}{R_ze_{\epsilon k}}
 =\sum_{j=0}^s\kappa^{-2-2j}A_{2j}(\omega;c,z)
      +O(\kappa^{-2s-4}).
\end{equation}
The $A_{2j}$ are even angular polynomials of degree at most $2j$, uniformly bounded on the fixed class and holomorphic in $z$. The first two are
\begin{equation}\label{eq:leadA}
 A_0=D^{-1},\qquad
 A_2=-D^{-3}\int(c\cdot\omega)^2-z/D^2.
\end{equation}
The first-slot conjugation in the corrected form restores holomorphic dependence despite the use of $\bar z$ in the adjoint construction. Cauchy's formula on a smaller fixed disk gives the same remainder order for $\partial_z R_z=-R_z^2$; no extra spatial derivative is introduced.

\subsection{The fixed-time heat term}
For $0\le j\le s$, elliptic bootstrap gives
\begin{equation}\label{eq:ellipticbootstrap}
 \norm u_{H^{j+2}}\le C(\norm{B_cu}_{H^j}+\norm u_2).
\end{equation}
Indeed, write $-D\Delta u=B_cu+c\cdot\nabla u$, use only $W^{j,\infty}$ bounds on $c$, and interpolate and absorb the intermediate Sobolev norm. Analytic-semigroup bounds and repeated bootstrap imply $e^{-tB_c}:L^2\to H^{s+2}$ at every fixed $t>0$, uniformly on the class; the adjoint has the same property. For odd final $s$, bootstrap the semigroup and $B_c$ times the semigroup through $H^{s+1}$ before the last application of~\eqref{eq:ellipticbootstrap}.

Set $A_c=R_0e^{-TB_c/2}$. Both $A_c$ and $A_c^*$ map $L^2$ to $H^{s+2}$. Duality therefore yields $\norm{A_ce_k}_2+\norm{A_c^*e_k}_2\le C_T\kappa^{-s-2}$ and
\begin{equation}\label{eq:heatdual}
 |\ip{e_k}{R_0^2e^{-TB_c}e_k}|
 =|\ip{A_c^*e_k}{A_ce_k}|
 \le C_T\kappa^{-2s-4}.
\end{equation}
The operator here is $A_c^2$, not $A_c^*A_c$; no normality is assumed. Combining~\eqref{eq:pairedexpansion}, its $z$ derivative, and~\eqref{eq:heatdual} gives the observed covariance deficit
\begin{equation}\label{eq:diagdeficit}
 \lambda_k^2[\ip{e_k}{K_T(0)e_k}-\ip{e_k}{K_T(c)e_k}]
 =\sum_{j=0}^{s-1}\kappa^{-2j}d_j(\omega;c,D,T)+O(\kappa^{-2s}),
 \quad d_0=D^{-1}\int(c\cdot\omega)^2.
\end{equation}
Each $d_j$ is an even angular polynomial of degree at most $2j+2$. The reversible $z$ contribution cancels; there is no unremoved $1/T$ offset in $d_0$.

\subsection{The high-pass trace}
For the probe~\eqref{eq:probe}, $|\widehat g(\xi)|^2$ has a zero of order $4s$ at the origin. Multiplying it by any $|\xi|^{-2j}d_j(\xi/|\xi|)$ in~\eqref{eq:diagdeficit} leaves a polynomial multiplier times the squared transform of $\psi$: angular degree at most $2j+2$ and $j<s$ leave sufficient even radial powers. Its inverse Fourier transform is a derivative of the autocorrelation of $\psi$, supported in a ball of radius less than one. Poisson summation at integer $m\ge1$ therefore has no nonzero image terms. The zero mode of the relevant high-pass multipliers vanishes.

For the leading term, Parseval and radial symmetry give
\begin{equation}\label{eq:leadingtrace}
 \int_{\R^2}|\widehat g(\xi)|^2
    D^{-1}\int_{\T^2}(c\cdot\xi/|\xi|)^2\dd x\dd\xi
 =\frac1{2D}\int_{\T^2}|c|^2=\frac\sigma2.
\end{equation}
The other retained terms give exact multiples of $m^{-2j}$. The weighted remainder sums to $O(m^{-2s})$ because of the zero at the origin and rapid decay at infinity. This proves~\eqref{eq:expansion} without assuming a large observation duration or supplying a current template.

\section{Quadratic fluctuations and finite acquisition}\label{app:noise}
We give the stochastic estimate used in Proposition~\ref{prop:biasnoise}; the argument is for a fixed probe and fixed $T$. Under stationary Brownian motion, at a fixed offset of the $m\times m$ tiling, the compact probes have disjoint gradient supports. It\^o's formula writes
\begin{equation}\label{eq:martdecomp}
 \OO(Hg_j)=M_j+e_j,\qquad
 M_j=\sqrt{2D}\int_0^T\nabla g_j(X_t)\cdot\dd W_t,
 \qquad |e_j|\le2\norm g_\infty.
\end{equation}
The signs of the endpoint terms do not affect the bounds. Write $B_j=\langle M_j\rangle_T$. The torus heat kernel, split at time $h^2$, gives
\begin{equation}\label{eq:bracketfirst}
 \sup_x\E_xB_j\le C\log(em).
\end{equation}
The elementary Kac moment bound for a positive additive functional follows by integrating over ordered times and applying the Markov property successively; the resulting $p$th moment is at most $p![C\log(em)]^p$. This is the classical additive-functional moment method~\cite{fitzsimmons1999}. Combining it with the exponential martingale inequality and a union bound over $m^2$ cells yields
\begin{equation}\label{eq:maxmart}
 \E\max_j\sup_{t\le T}|M_j(t)|^4\le C\log^6(em).
\end{equation}
The martingales are not independent. Disjoint supports imply vanishing cross variation, which is enough for
\begin{equation}\label{eq:quadraticmart}
 N_m=\sum_j(M_j^2-B_j),\qquad
 \langle N_m\rangle_T\le
 4\max_j\sup_{t\le T}|M_j(t)|^2\sum_jB_j,
 \qquad\sum_jB_j\le Cm^2.
\end{equation}
The Burkholder--Davis--Gundy inequality then gives $\norm{N_m}_{L^4}\le Cm\log^{3/2}(em)$.

The centered sum of brackets is an additive functional of a mean-zero density of the form $m^2F(mX_t)$ with uniformly bounded smooth periodic $F$. Its Brownian Poisson solution has bounded size and gradient $O(m)$; applying It\^o once more gives an $L^4$ bound $Cm$. Disjoint endpoint supports give $\sum_j e_j^2\le C$, while Cauchy--Schwarz bounds the cross term $\sum_jM_je_j$ in $L^4$ by $Cm$. Averaging over the tiling offset by Minkowski gives
\begin{equation}\label{eq:L4brownian}
 \norm{W_m-\beta_m}_{L^4(P_0)}\le Cm\log^{3/2}(em).
\end{equation}
For a bounded solenoidal drift, the same-diffusion likelihood satisfies
\begin{equation}\label{eq:L2likelihood}
 \E_0\ell_c^2=\E_{2c}e^{V_c}
 \le\exp\{T\norm c_\infty^2/(2D)\}.
\end{equation}
H\"older applied to~\eqref{eq:L4brownian}, followed by centering about the true expectation, proves~\eqref{eq:noise}. This does not compare laws with different diffusion tensors.

For finite acquisition, $|\OO(e_k)|\le T$. Replacing each integral by one with absolute error at most $e$ changes its squared modulus by at most $2Te+e^2$. The total absolute quadratic weight at scale $M$ is $O(M^4)$. This proves~\eqref{eq:finiteacq} after the finite weighted scale sum. Truncating $\norm k_\infty\le M^2$ gives the stated $O(M^{-2s-2})$ tail by choosing a sufficiently high, fixed rapid-decay bound for $\widehat g$. These estimates are deterministic and do not assert that pixelization, numerical Fourier transforms, or localizations meet the requisite errors automatically.

\section{Constant-tensor and density calibration}\label{app:nuisance}
This appendix gives the extensions needed for the unknown-background part of Theorem~\ref{thm:main}. The smoothness radius for the density is explicitly two derivatives higher than the current radius. The additional uniform estimates are not consequences of merely knowing that each individual density is smooth.

\subsection{Weighted resolvents and the leading coefficient}
For constant $A$, the forward and weighted-adjoint drifts are
\begin{equation}\label{eq:weighteddrifts}
 b_+=A\nabla\log\rho+c,\qquad b_-=A\nabla\log\rho-c,
 \qquad\diver b_\pm=A:\nabla^2\log\rho\mp c\cdot\nabla\log\rho.
\end{equation}
Thus $b_\pm$ have uniform $C^s$ bounds and their divergences have uniform $H^s$ bounds. The weighted Poincar\'e gap is at least $4\pi^2d_-\ell/u$. The analogue of~\eqref{eq:resonanceidentity} is
\begin{equation}\label{eq:controlleddivergence}
 b_l\cdot\omega=\kappa^{-1}[b_l\cdot(K+L)-b_l\cdot L].
\end{equation}
More explicitly, for each homogeneous constant-coefficient operator $M_j$ of order $j$ used in the recurrence, with coefficients uniformly bounded in $\omega$,
\begin{equation}\label{eq:divmodulation}
\begin{aligned}
 \norm{P[e_kM_s(b\cdot\omega)]}_{H^{-1}}
 &\le C\kappa^{-1}\bigl(\norm b_{H^s}+\norm{\diver b}_{H^s}\bigr),\\
 \norm{P[e_kM_{s+1}(b\cdot\omega)]}_{H^{-1}}
 &\le C\bigl(\norm b_{H^s}+\norm{\diver b}_{H^s}\bigr).
\end{aligned}
\end{equation}
Here $P$ removes the Lebesgue zero mode for the Fourier estimate. When $|L|\le2\kappa$, the first term of~\eqref{eq:controlleddivergence} cancels the possible denominator $|K+L|$, while $b_l\cdot L$ is a Fourier coefficient of $\diver b$ up to a factor of $i$. Nonzero lattice modes have $|K+L|\ge2\pi$. When $|L|>2\kappa$, the bound $|K+L|\ge|L|/2$ supplies the derivative gain. For $P_\rho f=f-\int\rho f$ and a weighted-mean-zero test $w$,
\[
 \ip{w}{P_\rho f}_\rho=\ip{\rho w}{Pf},\qquad
 \int\rho w=0,\qquad
 \norm{\rho w}_{H^1}\le C\norm w_{H^1_\rho}.
\]
Consequently $\norm{P_\rho f}_{H^{-1}_\rho}\le C\norm{Pf}_{H^{-1}}$; this step uses only the known $C^1$ density bound. Thus the additional divergence regularity, supplied by~\eqref{eq:weighteddrifts}, replaces exact solenoidality; it is not an extra bound on $s+1$ derivatives of $c$. The finite recurrence has $D$ replaced by $d(\omega)=\omega^\trans A\omega$ and $2D\omega$ replaced by $2A\omega$; forward and adjoint recurrences use $b_+$ and $b_-$. Their residual norms are still $O(\kappa^{-s-2})$.

Use the weighted projection $P_\rho f=f-\mu(f)$ with $\mu(f)=\int\rho f$. Before differentiating in $z$, the projected corrected form retains
\begin{equation}\label{eq:weightedprojection}
 -\overline{\mu(e_k)}\mu(V_k)-\overline{\mu(W_k)}\mu(e_k)
       +z\overline{\mu(W_k)}\mu(V_k).
\end{equation}
The density bound gives $\mu(e_k)=O(\kappa^{-s-2})$; the approximate-function means are $O(\kappa^{-s-3})$. The first two terms are therefore $O(\kappa^{-2s-5})$, and the last is smaller. Weighted elliptic bootstrap and the adjoint heat argument also use only the displayed density/current bounds. This preserves the finite-$T$ expansion with the same useful remainder order.

At leading nontrivial order, integration by parts yields
\begin{equation}\label{eq:weightedlead}
 \int\rho\big[(b_+\cdot u)^2+2(Au)\cdot\nabla(b_+\cdot u)\big]
 =\int\rho\big[(c\cdot u)^2-(A\nabla\log\rho\cdot u)^2\big]
 =u^\trans Eu.
\end{equation}
Here the cross terms cancel after the derivative is moved onto $\rho$. For $\phi_k=P_\rho e_k$, the paired covariance diagonal obeys
\begin{equation}\label{eq:weighteddiag}
 \nu_k^2\ip{\phi_k}{K_T\phi_k}_\rho
 =\frac{\kappa^2}{d(u_k)}-\frac1{Td(u_k)^2}
       -\frac{u_k^\trans Eu_k}{d(u_k)^3}
       +\sum_{j=1}^{s-1}\kappa^{-2j}r_j(u_k)+O(\kappa^{-2s}).
\end{equation}
The retained angular functions $r_j$ have uniformly bounded derivatives on the circle; their denominators are powers of $d(u)$ and are bounded away from zero.

The actual observation is uncentered:
\begin{equation}\label{eq:rawmeans}
 \frac{\E|\OO(e_k)|^2}{2T}
 =\ip{\phi_k}{K_T\phi_k}_\rho+\frac T2|\mu(e_k)|^2.
\end{equation}
Since $\nu_k^2|\mu(e_k)|^2\le C|k|^{-2s}$, the added term has weighted sum $O(m^{-2s})$. It need not be small at coarse resolution. The construction never subtracts the unknown true Fourier means.

\subsection{Anisotropic lattice control and angular inversion}
The exact scalar Poisson identity from Appendix~\ref{app:upper} must not be applied to the rational anisotropic angular coefficients. Instead, each radial-weighted coefficient has sufficient integrable derivatives. The zero of order $4s$ in $|\widehat g|^2$ leaves, in the worst retained term, an $O(r^{2s+2})$ radial factor near the origin. Differentiating through order $2s+3$ gives at worst $O(r^{-1})$, integrable in two dimensions. Away from the origin the Fourier transform decays rapidly. Thus these weighted coefficients lie uniformly in $W^{2s+3,1}(\R^2)$. Poisson summation has error $O(m^{-2s-3})$; multiplication by the largest growing factor $m^2$ leaves $O(m^{-2s-1})$. This justifies~\eqref{eq:tensorexpansion}. An affine change of coordinates changes the reciprocal lattice as well as the angular denominator; the original square lattice is not silently retained after whitening.

For completeness, diagonalize $A$ orthogonally with eigenvalues $a,b>0$. The diagonal entries of $\MM(A)$ are $[\sqrt a(\sqrt a+\sqrt b)]^{-1}$ and $[\sqrt b(\sqrt a+\sqrt b)]^{-1}$, giving~\eqref{eq:angular} and its inverse. Equivalently, the spatial-sign covariance of shape $A^{-1}$ is $A^{-1/2}/\tr(A^{-1/2})$, and the two-dimensional angular change of variables introduces the factor $1/\sqrt{\det A}$~\cite{duerre2014}. The contractions
\begin{equation}\label{eq:angularcontractions}
 \av\frac1{d(u)}=\frac1{\sqrt{\det A}},\qquad
 \av\frac{uu^\trans}{d(u)^2}
 =\frac{A^{-1}}{2\sqrt{\det A}}
\end{equation}
prove~\eqref{eq:inversekinetic} by taking $\tr(AB_0)$.

Write the scales as $M_j=2^jm$, $j=0,\ldots,s$. Intercept weights $w_j$ and slope weights $v_j$ are the solutions of the finite Laurent systems
\begin{align}
 &\sum_jw_j4^j=0,\quad\sum_jw_j=1,\quad
   \sum_jw_j4^{-j\ell}=0\quad(1\le\ell<s),\label{eq:interceptweights}\\
 &\sum_jv_j4^j=1,\quad\sum_jv_j=0,\quad
   \sum_jv_j4^{-j\ell}=0\quad(1\le\ell<s).
 \label{eq:slopeweights}
\end{align}
Then $\widehat B_0=\sum_jw_j\overline Y_{M_j}$ and the raw angular estimate is $(Gm^2)^{-1}\sum_jv_j\overline Y_{M_j}$. This order of operations removes the growing nuisance term before nonlinear inversion. For $s=12$ it requires 13 scales through $4096m$; no useful small-sample budget follows from the polynomial rate alone.

\subsection{Noise for the anisotropic instrument}
With $\partial_{ai}=\partial_a\partial_i$ denoting a mixed second derivative, the equivalent real-space statistic is
\begin{equation}\label{eq:hessianstat}
 (Y_m)_{ij}=\frac1{2Th^2}\sum_{a=1}^2\int
 \OO(-\partial_{ai}g_{h,y})\OO(-\partial_{aj}g_{h,y})\dd y.
\end{equation}
For the proof under stationary Brownian motion with the same true $A$, solve
$H_Aq_{ai,A}=-\partial_{ai}g$ on $\R^2$, with $H_A=-A:\nabla^2$. These inverse potentials depend on $A$ only in the analysis, not in the observable. They are generally not compactly supported. The high-pass factor in $g=(-\Delta)^s\psi/\norm{(-\Delta)^s\psi}_2$ gives the uniform tails
\begin{equation}\label{eq:noncompacttails}
 |\partial^\alpha q_{ai,A}(x)|\le C_\alpha(1+|x|)^{-2s-2-|\alpha|}.
\end{equation}
A unit-cube partition of unity therefore decomposes each potential into compact smooth pieces with absolutely summable coefficients and uniform finite derivative bounds.

Apply the proof of Appendix~\ref{app:noise} to any one or two such normalized pieces. Their integer displacements are fixed across the tiling. The number of active gradients is uniformly bounded independently of the distance between the two pieces; distant supports do not require a larger enclosing support in the heat bound. Bounded overlap replaces exact disjointness in~\eqref{eq:quadraticmart}. Polarization controls bilinear products. Summing the $L^4$ bounds with the absolutely summable products of coefficients yields
\begin{equation}\label{eq:tensorL4}
 \norm{(Y_m)_{ij}-\E_{A,1,0}(Y_m)_{ij}}_{L^4}
 \le Cm\log^{3/2}(em).
\end{equation}
This localization is necessary: claiming that $H_A^{-1}(-\partial_{ai}g)$ inherits compact support would be incorrect.

For the target stationary density and drift $b_+$, the likelihood against that Brownian reference is
\begin{equation}\label{eq:initialfactor}
 \ell=\rho(X_0)\exp\{Z_b-V_b/2\},\qquad
 V_b=\frac12\int_0^T b_+^\trans A^{-1}b_+(X_t)\dd t,
 \quad\E_{\rm ref}\ell^2\le u^2e^{T\norm{b_+}_\infty^2/(2d_-)}.
\end{equation}
The initial factor is indispensable; no stationarity of the auxiliary doubled drift is required for the last bound. H\"older and~\eqref{eq:tensorL4} give variance $Cm^2\log^3(em)$ for each tensor entry. Finite weighted scale sums and clipping prove~\eqref{eq:tensorrisk}.

These bounds are for a finite-resolution procedure, not a lower limit on all tensor estimators for ideal complete records. In fact, along dyadic $m=2^j$, the variance of $Y_m/m^2$ is summable and its mean tends to $G\MM(A)$. Chebyshev and Borel--Cantelli give
\begin{equation}\label{eq:idealconstantA}
 4^{-j}Y_{2^j}(\OO)\longrightarrow G\MM(A)\quad\text{almost surely}
\end{equation}
from a single exact record, also under the stated nonuniform-density class. The inverse in~\eqref{eq:inversekinetic} identifies constant $A$. This ideal limit uses infinitely many spatial resolutions. At fixed $A$, different positive-density, bounded-drift finite-time path laws are mutually absolutely continuous by~\eqref{eq:initialfactor}, as are their occupation push-forwards. Therefore one common estimator cannot identify every stationary density exactly almost surely from one record. Exact constant-tensor recovery does not make density estimation disappear.

\subsection{The density correction and its finite instrument}
Let $\chi$ be a fixed real even smooth Fourier cutoff, one on the unit ball and zero outside the ball of radius two. From the pilot records form
\begin{equation}\label{eq:densitypilot}
 \widetilde\rho_K(x)=\sum_k\chi(k/K)
   \left[\frac1{n_0T}\sum_{i\in\mathrm{pilot}}\OO_i(e_{-k})\right]e_k(x).
\end{equation}
Each normalized occupation integral has magnitude at most one. Independence is only between records. Parseval gives variance $CK^4/n_0$ in $H^1$, while $\rho\in H^{s+2}$ gives approximation error $CK^{-2s-2}$. The mean cutoff approximation $\rho_K$ is feasible for~\eqref{eq:densityconstraints} for sufficiently large $K$, with fixed $Q$ chosen to include its uniform $C^2$ bound. Hilbert projection is unique and nonexpansive in this finite-dimensional space, proving~\eqref{eq:densityrisk}. A feasible approximate projection with $H^1$ error $\eta_{\rm opt}$ adds $C\eta_{\rm opt}^2$.

To verify~\eqref{eq:scoreidentity}, expand the square of $\nabla\log\rho-\nabla\log q$ and integrate the cross term by parts. Positivity of both densities and the bounded gradient of $q$ give
\begin{equation}\label{eq:fisherremainderbound}
 \norm{J-\int\rho \mathcal S(q)}_F
 \le C\norm{\rho-q}_{H^1}^2.
\end{equation}
Conditional on the pilot, $\mathcal S(q)$ is uniformly bounded by the constraints, so the evaluation error is $Cn_1^{-1/2}$. Consequently
\begin{equation}\label{eq:fishererrorfull}
 \E\norm{\widehat J-J}_F
 \le C[n_1^{-1/2}+K^4/n_0+K^{-2s-2}].
\end{equation}
At $K\asymp n_0^{1/(2s+6)}$, the last two terms have order $n_0^{-(s+1)/(s+3)}$, at most root-$N$ for $s\ge1$.

For a literal finite Fourier instrument, put $U=2u$ and $r=1-q/U$, so $0\le r\le r_*:=1-\ell/(4u)<1$. Replace the reciprocals in $\mathcal S(q)$ by
\begin{equation}\label{eq:reciprocalseries}
 q^{-1}\simeq U^{-1}\sum_{l=0}^Lr^l,\qquad
 q^{-2}\simeq U^{-2}\sum_{l=0}^L(l+1)r^l.
\end{equation}
The uniform score error is at most $C(L+2)r_*^{L+1}$. Choosing $L=C_0\log(eN)$ with a sufficiently large fixed $C_0$ makes it $O(N^{-2})$. The resulting score polynomial has degree at most $2K(L+2)$ and needs only $O(K^2\log^2(eN))$ channels.

The tensor cutoff needs $O_s(m^4)$ channels, and its entropy acquisition allowance is~\eqref{eq:finiteacq}. Normalized pilot Fourier errors at most $\eta_p$ add $CK^4\eta_p^2$ to the squared pilot bound. Held-out integral error $e_h$ adds at most $CK(L+2)e_h/T$ to the finite score evaluation, because its coefficient $\ell^1$ norm is bounded by $CK(L+2)$ using Parseval. These errors, approximate projection, and numerical weight errors must be budgeted separately. Finally, bounded true $B_0,J$ and clipped $\widehat A$ justify the deterministic product split following~\eqref{eq:finalestimator}, without assuming independence among the held-out estimates.

\section{Harmonic-coordinate transfer on the restricted class}\label{app:geometry}
All constants in this appendix are uniform only on the class in Section~\ref{sec:geometry}. They depend on the fixed geometric and ellipticity bounds. Coordinate push-forwards and harmonic-coordinate energies are standard tools in anisotropic conductivity and homogenization~\cite{astala2004,desbrun2009}; the estimates here concern the specified occupation experiment.

\subsection{The exact map and the signed energy identity}
Change variables $x=F(y)$ in the weak divergence equation. Since $\det DF=1$ and $A(Fy)=DDFDF^\trans$, each component of $H=F^{-1}$ is $A$-harmonic. The periodic correction of the degree-one lift is unique after its mean is fixed. Translation does not affect the squared Fourier integrals used by the entropy statistic. Direct substitution gives $DHADH^\trans=DI$ and~\eqref{eq:invariance}.

Let $w_i=\widehat H_i-H_i$ and $\Delta A=\widehat A-A$. Subtracting the two weak equations gives
\begin{equation}\label{eq:mapenergy}
 \int\nabla w_i\cdot\widehat A\nabla w_i
 =-\int\nabla w_i\cdot\Delta A\nabla H_i.
\end{equation}
Uniform ellipticity, bounded $DH$, and Poincar\'e's inequality imply
$\norm{w}_{H^1}^2\le C\norm{\Delta A}_{L^2}^2$.
Both tensor fields lie in a common spectral interval, so
$\norm{\Delta A}_{L^2}^2\le C\int\norm{\Delta A}_F$.
Taking expectations and using Jensen gives the first bound in~\eqref{eq:geostability}.

Expansion of the energy, followed by the weak equation for $\widehat H_i$, gives the exact signed identity
\begin{equation}\label{eq:signedenergy}
 \widehat E_{ij}-D\delta_{ij}
 =\int\nabla H_i\cdot\Delta A\nabla H_j
       -\int\nabla w_i\cdot\widehat A\nabla w_j.
\end{equation}
The second term has a minus sign. Both terms are bounded in absolute value by $C\int\norm{\Delta A}_F$. Scalar clipping does not increase distance to the true $D\in[d_0,d_1]$, proving the second bound in~\eqref{eq:geostability}. This avoids losing a square root in the scalar estimate.

\subsection{Transfer of the actual measured moments}
Condition on the calibration records. Stationarity and uniform density in the physical coordinates imply, on an independent evaluation record,
\begin{equation}\label{eq:phaseperturbation}
 \E_{\mathrm{eval}}|\OO(e_k\circ\widehat H)-\OO(e_k\circ H)|
 \le 2\pi |k|T\norm{\widehat H-H}_{L^1}.
\end{equation}
Each integral has modulus at most $T$, so the corresponding squared moduli differ in expected absolute value by at most
$4\pi |k|T^2\norm{\widehat H-H}_{L^1}$.
The finite or rapidly decaying weights obey
\begin{equation}\label{eq:transferweights}
 \sum_{k\ne0}\nu_k^2p_{m,k}|k|\le Cm^5,
 \qquad \sum_{k\ne0}\nu_kp_{m,k}\le Cm^2.
\end{equation}
The first inequality controls the learned-map substitution. At the true map, the scalar diffusion lies in a compact interval, the baseline has derivative $O(m^2)$ with respect to $D$, and the expectation of the uncentered quadratic statistic is $O(m^2)$. Compare the map first, and then compare diffusion scalars at the true map. This order gives $Cm^5\sqrt{\varepsilon_A}+Cm^2\varepsilon_A$, without multiplying dependent calibration errors. Summing the fixed Richardson weights and adding the base bias and noise proves~\eqref{eq:transfer}.

Take $m$ no larger than fixed multiples of
$[n/\log^3(en)]^{1/(4s+2)}$ and $\varepsilon_A^{-1/(4s+10)}$, with integer rounding and a fixed minimum scale. Balancing the bias against each restriction yields~\eqref{eq:transferoptimized}. It is an error propagation result conditional on the base scalar estimates and the supplied calibration error, not a matching minimax theorem for the geometric class.

For measured normalized records at $W_1$ distance at most $\delta$, a smooth implemented map with known Lipschitz constant $L_H$ gives phase-integral errors $2\pi T|k|L_H\delta$. Linear and quadratic perturbations of the squared integrals give~\eqref{eq:transformedacq}. Alternatively, a uniform direct integral error $e$ gives $C_sm^4(e+e^2/(2T))$. These acquisition budgets apply to the transformed observables themselves, not to a presumed finite original-coordinate Fourier representation.

\subsection{A constant-determinant field outside the class}
Constant determinant alone does not certify~\eqref{eq:pushforward}. For example,
\begin{equation}\label{eq:foil}
\begin{gathered}
 A=\diag(a(x_1),D^2/a(x_1)),\qquad 0<q<1,\\
 a(x_1)=D[1+q\cos(2\pi x_1)].
\end{gathered}
\end{equation}
has determinant $D^2$, but its harmonic coordinate has $H_1'=D\sqrt{1-q^2}/a$ and nonconstant Jacobian. The transformed tensor is not constant. A small PDE residual is therefore not a geometric class-membership test, and no calibrated statistical test of that class is supplied.

\section{Local tensor calibration and its premises}\label{app:calibration}
This appendix records the separate variable-tensor input used in~\eqref{eq:localbound}. Assume a fixed ellipticity interval $[\lambda,\Lambda]$, a fixed $C^2$ bound on $A$, a fixed $C^1$ bound on the full It\^o drift $b$, and a stationary density bounded between $\ell$ and $u$. The loss is integrated Frobenius error in the specified physical coordinates. Trajectory estimators of local anisotropic diffusion, such as the filtered covariance methods of Domingues, Coifman, and Haji-Akbari~\cite{domingues2023}, use temporal increments; that observation resource is not available here.

\subsection{A same-record quadratic measure}
Fix $w=11/50$ and the normalized Gaussian high-pass probe
\begin{equation}\label{eq:gaussianprobe}
 g_G=\frac{-\Delta e^{-|x|^2/(2w^2)}}{\norm{-\Delta e^{-|x|^2/(2w^2)}}_2},
 \qquad G_G=\int_{\R^2}|\nabla g_G|^2.
\end{equation}
Using $\partial_{ai}=\partial_a\partial_i$ as in Appendix~\ref{app:nuisance}, periodize $g_G((x-y)/h)$ and put $f_{ai,h,y}=-\partial_{ai}g_{G,h,y}$. For one record define the matrix-valued measure
\begin{equation}\label{eq:localmeasure}
 Z_h(\OO;\dd y)_{ij}
 =\frac1{2TG_G}\sum_{a=1}^2
       \OO(f_{ai,h,y})\OO(f_{aj,h,y})\dd y,
 \qquad \mu=\OO/T.
\end{equation}
There is no $h^{-2}$ prefactor in this local measure. Its leading comparison is $\MM(A)\mu$, not $\MM(A)\rho\dd y$ for each finite record.

For a smooth normalized smoothing kernel $\kappa_r$, let
\begin{equation}\label{eq:localratio}
 d_{N,r}(x)=\frac1N\sum_i\mu_i(\kappa_r(x-\cdot)),\quad
 z_{N,h,r}(x)=\frac1N\sum_iZ_h(\OO_i;\kappa_r(x-\cdot)),\quad
 U(x)=\frac{z_{N,h,r}(x)}{\max\{d_{N,r}(x),\ell/2\}}.
\end{equation}
Symmetrize $U$, clip its eigenvalues to $[1/(2\Lambda),1/(2\lambda)]$, apply
$M\mapsto M^{-2}/\tr(M^{-1})$, and clip the resulting tensor to $[\lambda,\Lambda]$. Each numerator is formed from products within one record and only then pooled. The denominator is the measured occupation mass from the same records. Replacing it by one in a nonuniform-density model would in general estimate $A/\rho$, not $A$.

\subsection{Analytic estimates behind the finite bound}
Write $L_t=\log(e/t)$. The source analytic estimates give
\begin{equation}\label{eq:localfinite}
 \E\int\norm{\widehat A-A}_F
 \le C\left[r+\frac hr+h\sqrt{L_h}
           +\frac{h\sqrt{L_h}}{r\sqrt N}
           +e^{-cN/L_r}\right]
\end{equation}
for sufficiently small $h,r$. We specify the stochastic inputs rather than treating the deterministic decoder algebra as their proof.

The frozen inverse potentials have summable derivative tails. A compact partition decomposes them into translated pieces with bounded overlap; the displacement of each piece is fixed across the tiling. For a signed spatial test $\chi$, the centered quadratic martingale expression satisfies
\begin{equation}\label{eq:localmartingale}
 \Xi_h(\chi)=\int\chi(y)
 [M_y^1(T)M_y^2(T)-\langle M_y^1,M_y^2\rangle_T]\dd y,
 \quad \E\Xi_h=0,\quad
 \norm{\Xi_h(\chi)}_{L^2}\le Ch\sqrt{L_h}\norm{\chi}_2.
\end{equation}
For a normalized compact piece, its bracket $V$ obeys
$\sup_x\E_xV\le CL_h$, $\E_\rho V\le C$, and $\E_\rho V^2\le CL_h$.
The last estimate is a stationary, rather than a supremum-start, Kac bound. For weighted sums of $M_j^2-V_j$, It\^o's fourth-moment identity and bounded gradient overlap give an $L^2$ square bounded by $CL_h\sum_jw_j^2$. Integration over the lattice offset converts this to~\eqref{eq:localmartingale}. No independence of spatial pieces is assumed.

The exact It\^o decomposition has the form
\begin{equation}\label{eq:localito}
 \OO(f_y)=M_y+E_y+R_y,
 \quad E_y=q_y(X_0)-q_y(X_T),\quad
 R_y=\OO\big((A(\cdot)-A(y)):\nabla^2q_y+b\cdot\nabla q_y\big).
\end{equation}
Its estimates are $\E|M_y|^2\le C$, $\E|E_y|^2\le Ch^2$, and $\E|R_y|^2\le Ch^2L_h$ after the stated localization. The expected quadratic replacement error is at most
$Ch\sqrt{L_h}\norm{\chi}_1$.
Deterministic freezing gives an integrated error bounded by
$Ch(\norm{\chi}_1+\norm{\nabla\chi}_1)$.
Finally, occupation-mass concentration gives an integrated bad-denominator probability bounded by $Ce^{-cN/L_r}$. Applying the bounded, Lipschitz, twice-clipped decoder to these estimates yields~\eqref{eq:localfinite}. The formal packet verifies selected deterministic interfaces in this chain, not these stochastic assertions.

\subsection{Expected acquisition error}
Suppose the normalized measured record is a probability measure $\widetilde\mu_i$ with $W_1(\widetilde\mu_i,\mu_i)\le\delta$ for every record. The distortion may depend on that record. This hard bound is stronger than a mere mean transport bound. Let $F_h$ denote the vector of integrals in~\eqref{eq:localmeasure}. Transport and the source second-moment estimate give
\begin{equation}\label{eq:expectedtransport}
 \norm{\widetilde F_h-F_h}_{L^2}\le C_T\delta h^{-2},\qquad
 \E\norm{F_h}_{L^2}^2\le C,
\end{equation}
so Cauchy--Schwarz controls the expected quadratic-feature perturbation by
$C(\delta h^{-2}+\delta^2h^{-4})$.
The expected integrated mass perturbation is at most $C\delta/r$.
The floor event is handled by
\begin{equation}\label{eq:floorindicator}
 \mathbf1_{\{\widetilde d<\ell/2\}}
 \le\mathbf1_{\{d<3\ell/4\}}+4|\widetilde d-d|/\ell.
\end{equation}
Split the error against the bounded target tensor; do not bound this event by multiplying an unbounded random numerator by its indicator. Adding these acquisition terms to~\eqref{eq:localfinite}, taking $h=r^2$ and $r$ of order $\max\{\delta^{1/5},e^{-a\sqrt N}\}$, and allowing an independent implementation error $\tau$, gives~\eqref{eq:localbound}, with constants and a possibly smaller exponential constant. This retained expected-error refinement originated in the supplied blinded critic; it is not a new strengthening introduced by this manuscript.

\section{Two tensor-acquisition lower constructions}\label{app:acqlower}
The coordinate gauge in anisotropic conductivity is classical~\cite{astala2004}. Here the observation equality follows directly from the acquisition map or cell labels, not from boundary conductivity data. Both constructions below have $\rho=1$ and $\sigma=0$.

\subsection{An unknown fixed spatial calibration}
Let $X$ be stationary Brownian motion with diffusion $DI$, and set $Y=F(X)$ for an area-preserving diffeomorphism. Then
\begin{equation}\label{eq:pushbrownian}
 A_F(Fx)=DDF(x)DF(x)^\trans,\qquad
 b_F(Fx)=D\Delta F(x)=\diver A_F(Fx).
\end{equation}
This is a reversible diffusion. Applying the same unknown inverse calibration $F^{-1}$ to every record of $Y$ gives exactly the Brownian occupation law for every $N$, while
$W_1(F^{-1}_{\#}\mu_Y,\mu_Y)\le\norm{F^{-1}-\mathrm{id}}_\infty$ pathwise.

Use the shear
\begin{equation}\label{eq:shear}
 F_m(x)=(x_1+\gamma m^{-3}\sin(2\pi m x_2),x_2),
 \quad q_m=2\pi\gamma m^{-2},\quad v_m(x_2)=q_m\cos(2\pi m x_2).
\end{equation}
Its tensor is $D\bigl(\begin{smallmatrix}1+v_m^2&v_m\\v_m&1\end{smallmatrix}\bigr)$.
For fixed small $\gamma$, the tensors have a common $C^2$ bound, their drifts have a common $C^1$ bound, and their determinants equal $D^2$. Direct integration gives their distance from $DI$:
\begin{equation}\label{eq:shearseparation}
 \Delta_m=\frac D\pi\left[\sqrt2q_m+(2+q_m^2)
   \arcsin\frac{q_m}{\sqrt{2+q_m^2}}\right]
 \ge4\sqrt2D\gamma m^{-2}.
\end{equation}
Take $m=\lceil(\gamma/\delta)^{1/3}\rceil$ for small $\delta$. The two measured laws are identical, so the larger of the two expected tensor losses is at least $\Delta_m/2\ge c\delta^{2/3}$, independently of $N$. Replacing the shear amplitude by $\gamma m^{-r-1}$ gives $c\delta^{r/(r+1)}$ on a fixed $C^r$ tensor/$C^{r-1}$ drift class. The exponent $2/3$ has a matching deterministic interpolation statement within the specified shear orbit; it is not shown to be the sharp statistical exponent on the full tensor class.

\subsection{A known exact raster}
For a square raster of side $a=1/m$, take an area-preserving twist supported strictly inside each cell. In unit-cell coordinates let $R_0<1/2$,
\begin{equation}\label{eq:twist}
 \Psi_t(z)=\operatorname{Rot}(t\phi(|z|^2))z,\qquad
 \phi(s)=\begin{cases}\exp[-s/(R_0^2-s)],&s<R_0^2,\\0,&s\ge R_0^2,\end{cases}
 \qquad t=\gamma a^r.
\end{equation}
It is the identity near each cell boundary and preserves every cell label at every time. Thus Brownian motion and its push-forward have identical joint pixel-occupation laws for every number of records; no unknown raster or random acquisition noise is required.

Writing $z$ for the output local coordinate, $s=|z|^2$ and $z^\perp=(-z_2,z_1)$, the transformed tensor and drift are
\begin{align}
 A_t&=D\{I+2t\phi'(s)(z(z^\perp)^\trans+z^\perp z^\trans)
              +4t^2s\phi'(s)^2z^\perp(z^\perp)^\trans\},\label{eq:twisttensor}\\
 b_t&=\frac Da\{-4t^2s\phi'(s)^2z
                  +4t[s\phi''(s)+2\phi'(s)]z^\perp\}.\label{eq:twistdrift}
\end{align}
These fields obey uniform $C^r$ and $C^{r-1}$ bounds after cell rescaling. Their integrated tensor separation is at least
$2\sqrt2D\pi|t|\int_0^{R_0^2}\phi(s)\dd s$.
Identical data therefore give a tensor-risk floor $ca^r$. This argument concerns the specified raster channel; it does not establish indistinguishability for every finite collection of Fourier measurements. Both it and the shear construction permit anisotropy and an unknown reversible drift. Since both alternatives have entropy zero, neither proves an entropy-risk floor.

\clearpage
\begingroup
\small
\setlength{\bibsep}{3pt}
\bibliographystyle{unsrtnat}
\bibliography{references}
\endgroup
\end{document}